\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={},
pdftitle={Robust Projective Rigidity from Noisy Triangles}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\Law}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\PG}{PG}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\mode}{mode}
\begin{document}
\title[Robust projective rigidity]{Robust Projective Rigidity from Noisy Triangles}
\date{Preprint, December 2026}
\begin{abstract}
Let the points of a projective plane carry finite-valued random
variables. Suppose any two readings on a line predict every
other reading on it with error probability at most \(\eps\).
Suppose also that every pair and one noncollinear triple have
squared Hellinger distance at most \(\eps\) from the product of
their marginals. For sufficiently small absolute
\(\eps\), either every reading has an atom of mass \(1-O(\eps)\)
or the plane is finite Desarguesian and one random linear map
recovers the readings after partial relabelling with error
\(O(\eps)\) at each point. In a finite plane seven selected pair
tests suffice. Four recover a field subplane in the nonconcentrated
case. In rank at least three, two averaged tests give mean
recovery over finite local rings, uniformly in the ring and the rank.

We determine the sharp cost of replacing separate predictions
at the points by one affine rule for the entire linear map.
For mean local error up to one percent the Fano plane is extremal
both for uniform evaluations at distant pairs and for a uniform
input map. The latter curve involves the additive energy of binary
intervals. We also quantify the dependence needed to conceal a
false composition or subtraction. With exact predictions a nonzero
defect of image size \(d\) forces joint entropy deficit at least
\(r\max\{\log 2,\tfrac12\log d\}\) in rank \(r\). Both terms
are sharp.
\end{abstract}
\maketitle
{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Local prediction and projective coordinates}

Choose three independent uniform bits \(a,b,c\). The seven readings
\[
           a,\ b,\ c,\ a+b,\ b+c,\ a+c,\ a+b+c
\]
form the linear model of the Fano plane. Any two readings are
independent. On a line any two determine the third. Off a line
three readings are independent. Separate permutations of the seven
alphabets preserve independence and predictability. Even a single
bit flip changes the equations on all three lines through its point.

We ask how much of this construction is forced by the statistical
assertions alone. We start with the incidence structure of a
projective plane, finite or infinite, containing a quadrangle with
no three points collinear. Each point has its own finite alphabet.

The exact entropy model is closely related to partition representations
of matroids and their quasigroup equations
\cite{AbbeSpirkl,MatusPartitions}. Yashfe's Desargues theorem for
almost entropic polymatroids \cite[Theorem 18 and Remark 19]{Yashfe}
rules out a non-Desarguesian configuration in an almost
entropic matroid. We recover the field action on the observed
alphabets and one random linear map on the original probability
space. The error is measured at each point, independently of the
order of the plane.

For a nonempty finite set \(S\) let \(U_S\) denote uniform measure on it. Put
\[
 h^2(p,q)=\sum_x(\sqrt{p(x)}-\sqrt{q(x)})^2,\qquad
 e(Z\mid X,Y)=\min_D\Pr\{D(X,Y)\ne Z\}.
\]
The minimum ranges over arbitrary functions. Independence error
means \(h^2\) of the joint law from the product of its marginals.
A chart from an alphabet to \(V\) is a bijection between subsets
of the two sets. We count an undefined reading as an error.
To take the law of a reading we extend its chart arbitrarily to
the remaining letters.

Let \(X_P\) be finite-valued random variables on a common probability
space indexed by the points. Consider the following tests.
\begin{enumerate}
\item Every distinct pair has independence error at most \(\eps\).
\item On every ordered triple \(P,Q,R\) of distinct collinear points,
\(e(X_R\mid X_P,X_Q)\le\eps\).
\item One noncollinear triple has independence error at most \(\eps\).
\end{enumerate}
We use absolute smallness thresholds and write subscripts on
\(O(\cdot)\) for any dependence of the constant on parameters.

\begin{theorem}[Reconstruction of a plane]\label{plane}
For sufficiently small \(\eps\), including zero, either every
\(X_P\) has an atom of mass at least \(1-O(\eps)\), or the plane
is isomorphic to \(\PG(2,k)\) for a finite field \(k\).
In the second alternative there is a nonzero finite-dimensional
\(k\)-space \(V\) and there are charts \(\phi_P\) into \(V\)
with domain probability and relative image size at least
\(1-O(\eps)\) at each point. For chosen representatives
\(v_P\in k^3\) of the points there is a random linear map \(L\)
on the original probability space satisfying
\begin{equation}\label{local}
 \sup_P\Pr\{\phi_P(X_P)\ne L(v_P)\}=O(\eps),\qquad
 h^2(\Law(L),U_{\Hom_k(k^3,V)})=O(\eps).
\end{equation}
If coordinates over a finite field are given, the reconstruction
can use those coordinates.
\end{theorem}

The field multiplication is recovered from intersections of lines.
A single nearly independent triangle gives a nearly associative
table on a common core of \(n\) letters. Correcting the table
produces a group of order \(n(1+O(\eps))\). A further incidence
forces commutativity. The slopes then act by endomorphisms.
Two different endomorphisms disagree on at least half the group.
This separation turns each approximate multiplication and subtraction
identity into an exact identity.

\subsection{Which pairs suffice for reconstruction?}
Fix a triangle
\(A,B,C\) as in test three. Choose \(D\) on \(AB\) and \(J\) on
\(BC\), each distinct from the endpoints. Call these five points
the frame. A subplane is a projective plane with the induced
incidence, closed under joining its points and intersecting its lines.

\begin{theorem}[Independence on a frame]\label{sparse}
Assume tests two and three and the pair test only on
\[
                 (A,D),\quad (B,D),\quad (B,J),\quad (C,J).
\]
For sufficiently small \(\eps\), either every reading concentrates
as in Theorem~\ref{plane}, or there is a finite subplane
\(\Pi_0\) containing the frame on which all the conclusions of
Theorem~\ref{plane} hold. For its output size \(n=|V|\) and an
absolute constant \(\kappa>0\), its points are exactly those with
\[
          \max_{|S|\le n}\Pr\{X_P\in S\}\ge 1-\kappa .
\]
For \(P\in AB\setminus\{A\}\), independence error at most
\(\kappa\) with \(A\) suffices for membership.

In every finite plane one can choose at most three further pairs
\((A,P)\), using only incidence, so that testing these pairs forces
the conclusion of Theorem~\ref{plane} on the whole plane.
In given finite field coordinates one further pair suffices.
\end{theorem}

A side reading partitions \(V^2\). Translating either input
almost preserves this partition. Its classes agree, up to error
\(O(\eps)\), with the cosets of a subgroup of index either
\(n\) or at least \(2n\). This gap restores the original accuracy
at every intersection. Section~\ref{subplane} gives the proof.

\subsection{From planes to a common map}
Every plane through a fixed point supplies a linear model.
Comparison on shared lines identifies their additive groups,
and the fixed point makes the changes of coordinates consistent.

\begin{theorem}[A common map in arbitrary dimension]\label{rank}
On \(\PG(r-1,k)\), with \(r\ge3\) finite and \(k\) finite, fix
a point \(E\). Assume the first two tests and the third on one
triangle in each plane through \(E\). Outside the concentration
alternative of Theorem~\ref{plane} there are charts of the same
quality into one nonzero \(k\)-space \(V\) and a random linear map
\(L:k^r\to V\) with
\[
             \sup_P\Pr\{\phi_P(X_P)\ne L(v_P)\}=O(\eps).
\]
Its restriction to each plane through \(E\), viewed as a vector
space of dimension three, has squared Hellinger distance \(O(\eps)\)
from a uniform linear map. If the readings on some vector basis
have independence error at most \(\gamma\), then
\[
        h^2(\Law(L),U_{\Hom_k(k^r,V)})=O(\gamma+r\eps).
\]
\end{theorem}

In Theorem~\ref{rank} one may replace the pair tests by at most
five per plane through \(E\), choosing a frame on the tested
triangle in each plane. Indeed Theorem~\ref{sparse} then gives
the pair tests to order \(O(\eps)\) on that plane, by projection
and inversion of the charts, or by concentration. Every pair
lies in such a plane.

Theorem~\ref{rank} bounds the error at each point. Flipping one
uniformly chosen bit of a binary linear word gives error \(1/N\)
at each of its \(N\) points and changes the word on every outcome.
Section~\ref{examples} develops this example and the entropy
consequences of reconstruction.

Theorem~\ref{average} recovers a common map from two averages,
one over collinear triples and one over noncollinear triples.
Theorem~\ref{quotient} compares two systems. If the second can be
predicted from the first separately at each point with small mean
error, their reconstructed maps are related by a single affine
rule with small probability of error for the \emph{entire map}.

\subsection{The cost of a common prediction rule}
Suppose \(L:k^r\to V\) and \(M:k^r\to W\) are jointly random
linear maps over a finite field, with \(r\ge3\),
and the evaluations of \(L\) at any two independent vectors are
uniform on \(V^2\). Let \(\eta\) be the mean of the optimal errors
for predicting \(M(v_P)\) from \(L(v_P)\). Let \(p\) be the least
probability of error for predicting \(M\) by \(B L+b\) with
deterministic linear \(B,b\). For \(0\le e\le10^{-2}\), over
all such systems with \(\eta\le e\), Theorem~\ref{ringcurve} gives
\[
 \boxed{\quad\sup p=7x-21x^2,\qquad 3x-12x^2=e,\quad
                      0\le x\le1/200.\quad}
\]
The leading factor \(7/3\) comes from the seven Fano points.
A nonzero binary functional changes four readings. At first
order the local predictors can correct one of these four on
each failure, leaving three errors. The same affine rule also
minimizes the mean error among affine rules. Its sharp mean
error is \(e+x\), with leading factor \(4/3\).

Requiring \(L\) to be uniform on its full map space improves
both bounds at cubic order. The exact improvement depends on
the additive energy of a binary interval. The simultaneous
rearrangement inequality of Theorem~\ref{word} identifies the
extremal interval by reducing systems of word equations over
finite two-groups to binary linear systems.
When \(x=m/2^d>0\) in lowest terms on either curve,
the smallest input alphabet attaining the bound has \(2^d\)
letters. Requiring identical map laws doubles this minimum.
Theorem~\ref{triggers} describes all extremal local changes
for a uniform input map on the Fano plane.

Both curves hold over finite local rings. Seven carefully chosen
lifts of the Fano points preserve six lines and a signed additive
relation on each of the seven complements of lines.

\subsection{Recovering and comparing operators}
The same rings arise directly from incidence. On a side the
reading \(a+\alpha b\) always determines \(a\) given \(b\).
Lemma~\ref{shear} uses this asymmetry to recover singular
operators. Theorem~\ref{abstractlocal} identifies the quotient
of an abstract plane detected by its readings, and
Theorem~\ref{averagelocal} recovers a module over a given ring
from two averages in arbitrary rank.

Finally suppose separate prediction experiments give maps
\(\alpha,\beta,\gamma\). How much dependence among the inputs
can conceal a failure of \(\gamma=\beta\alpha\)?
Theorem~\ref{relationentropy} gives a lower bound for the joint
entropy deficit in terms of the image of \(\gamma-\beta\alpha\).
In particular, at zero error a false relation costs at least
one bit per basis vector, even for an image of size two.
Corollary~\ref{relationthreshold} gives a positive error threshold.
Over a discrete valuation ring the same bound controls the
precision of the relation modulo powers of the uniformizer.
Paired observations then recover integral lattices for the
limiting maps in Corollary~\ref{globaldiagram}.

\section{From the observations to partial Latin tables}\label{cores}

We use the following conventions for error estimates. A statement
holds with error \(u\) if its failure probability is at most \(u\).
All uses of a bounded number of tests allow the sum of their errors.
To change the sampling law we use
\begin{equation}\label{change}
        \E_p f\le 2\E_q f+2h^2(p,q) \qquad(0\le f\le1),
\end{equation}
by squaring \(\sqrt p=\sqrt q+(\sqrt p-\sqrt q)\).
The distance \(h\) obeys the triangle inequality and decreases under
maps by Cauchy--Schwarz on the fibres. For products the squared
distance is at most the sum of the factor distances, since
\(1-h^2/2\) is multiplicative. A coupling of error \(u\) gives
\(h^2\le2u\) by retaining the common submeasure.

\subsection{A common alphabet size}
Take a collinear triple \(X,Y,Z\) and retain the set \(D\) of triples
on which all three optimal predictors are correct. Every pair
projection is injective on \(D\). We call such a set a partial
Latin table. Its actual probability is at least \(1-3\eps\).
Write \(p_x,p_y,p_z\) for marginal masses, \(d_{xyz}\) for the joint
mass. On the positive part of the table,
\[
      \sum_D(\sqrt{d_{xyz}}-\sqrt{p_xp_z})^2=O(\eps),
\]
and similarly for the other two pairs. Indeed the restriction
followed by projection removes at most \(3\eps\) mass from the
original pair law, changing its square root by squared norm at
most \(3\eps\). Now apply the pair test. Subtracting two such
comparisons gives
\[
                 \sum_D p_z(\sqrt{p_x}-\sqrt{p_y})^2=O(\eps).
\]
For \(s,t>0\) set
\[
        d(s,t)=1-\exp(-|\log s-\log t|/2).
\]
Since \(p_xd(p_x,p_y)^2\le(\sqrt{p_x}-\sqrt{p_y})^2\), the two
displays give \(\E d(p_X,p_Y)^2=O(\eps)\) under the joint law.
Indeed on \(D\) use \(d_{xyz}\le 2p_xp_z+
2(\sqrt{d_{xyz}}-\sqrt{p_xp_z})^2\), and bound the complement
by its mass. By \eqref{change} this estimate holds for independent
draws as well.

Every pair lies on a line with a third point. The triangle inequality
for \(d\), which follows from subadditivity of \(1-e^{-u}\) on
\(u\ge0\), gives the estimate also for two independent draws at a
single point by inserting a draw at another point. Fix one point
and choose one mass \(\lambda>0\) there attaining at most the
average squared distance from a fresh draw there. Another use of
the triangle inequality shows that at every point
\[
                     \E d(p_{X_P},\lambda)^2=O(\eps).
\]
Keep the letters of mass in \([\lambda/2,2\lambda]\). The discarded
probability is \(O(\eps)\), and on the retained letters
\(\sum(\sqrt p-\sqrt\lambda)^2=O(\eps)\). Normalizing the constant
vector gives squared Hellinger distance \(O(\eps)\) from uniform
on this set.

Trim the tables to the retained sets. Each pair projection covers a
fraction \(1-O(\eps)\) of the corresponding uniform product by
\eqref{change}. If the three sizes are \(n_X,n_Y,n_Z\), then
\((1-O(\eps))n_Xn_Y\le |D|\le n_Z n_Y\). Permuting letters shows
that all sizes agree up to relative error \(O(\eps)\). Trim to the
smallest size \(n\), keeping the same estimates. If \(n=1\) every
variable concentrates. Assume now \(n\ge2\).

Thus each point has a core of \(n\) letters and the line tables have
density \(1-O(\eps)\) in each pair projection. A row or column of
such a table can be extended to a permutation. Completing every
row separately gives a total operation whose output on independent
uniform inputs is uniform. Any other completion therefore gives an
output within \(O(\eps)\) of uniform in total variation.

\subsection{Changing the independent triangle}
Every point is obtained from a noncollinear triangle using at most
two line predictions. For a point off the sides, intersect the line
from a vertex through this point with the opposite side. Predict
that intersection first. This gives maps in both directions between
the core triples of any two triangles, with actual error \(O(\eps)\)
for each map. Extend them arbitrarily on failures. Starting at the
triangle of test three, their composition is the identity with
error \(O(\eps)\) also for the uniform product on its cores by
\eqref{change}. The forward map is injective on the success set
and there agrees with a bijection between the two sets of \(n^3\)
triples. It follows by coupling and the Hellinger inequalities that
every noncollinear triangle has squared distance \(O(\eps)\) from
the product of the three core uniforms.

\section{Reconstruction of the additive group}\label{group}

\subsection{A nearly associative table}
Gowers and Long \cite[Section 1]{GowersLong} discuss group recovery
from partial associativity and attribute the near-exact case for
cancellative operations to Levi. Wang and Zhao
\cite[Lemma 4.1]{WangZhao} treat symmetric partial tables.
For a general partial Latin table we construct the group from
quotients of row permutations. Counting representations of its
elements controls the change in order.

\begin{lemma}\label{latin}
Suppose an operation on \(n\) letters agrees with a partial Latin
table on a fraction \(1-\delta\) of the pairs and fails associativity
on at most a fraction \(\delta\) of uniform independent triples.
For sufficiently small \(\delta\) there are a group \(\Gamma\)
of order \(n(1+O(\delta))\) and an injection \(i:S\to\Gamma\)
on at least \(n(1-O(\delta))\) letters such that
\[
                     i(xy)=i(x)i(y)
\]
with error \(O(\delta)\) on uniform pairs, counting exits from \(S\).
\end{lemma}
\begin{proof}
Complete the partial rows to permutations \(L_x\) and write
\(xy=L_xy\) for the modified product. Associativity still fails
with probability \(O(\delta)\). Compare the two computations
starting with the modified product. Each inner output is uniform
and independent of the remaining argument, so the first changed
table entry costs at most \(\delta\) at each of the four uses.

For permutations use normalized Hamming distance \(d_H\) and put
\[
          r(p)=\E_y d_H(pL_y,L_{py}).
\]
Bi-invariance and a change of variable give \(r(pq)\le r(p)+r(q)\)
and \(r(p^{-1})=r(p)\). The mean of \(r(L_x)\) is the modified
associativity error. Put \(a=10^{-4}\). Keep in \(S\) the rows
with \(r(L_x)\le a\) and at most an \(a\)-fraction of holes.
Then \(\theta=1-|S|/n=O(\delta)\), which we take at most \(a\).
Distinct retained rows have distance at least \(1-2a\).

Consider \(\mathcal P=\{L_xL_y^{-1}:x,y\in S\}\). Its members
satisfy \(r(p)\le2a\). Two members at distance at most \(1/4\)
are within \(0.02\). Indeed choose \(u\) with \(pu,qu\in S\)
and \(pL_u,qL_u\) within \(0.01\) of \(L_{pu},L_{qu}\),
respectively. The excluded proportion is at most
\(2\theta+4a/0.01<1\). The two retained rows must coincide by
separation. The claim follows, so distance at most \(1/4\)
defines an equivalence relation on \(\mathcal P\).

For \(p,q\in\mathcal P\), choose \(u,pqu\in S\) with
\(d_H(pqL_u,L_{pqu})\le0.01\), by the same estimate.
Thus \(pq\) lies within \(0.01\) of a member of \(\mathcal P\).
Multiply classes by this rounding. Changing representatives and
roundings costs at most \(0.06\), giving the same class. The two
bracketings of three representatives each lie within \(0.02\) of
the permutation product. The identity and inverses already lie
in \(\mathcal P\). This defines a group \(\Gamma\).

Round each \(L_x\) with \(x\in S\) within \(0.01\) by the same
argument and let \(i(x)\) be its class. Separation gives injectivity.
When \(x,y,xy\in S\) and \(d_H(L_xL_y,L_{xy})\le0.1\), the rounded
product lies within \(0.14\) of the representative for \(i(xy)\).
The excluded proportion is \(O(\delta)\), and restoring the original
product costs at most \(\delta\).

For every representative \(p\in\mathcal P\) at least \(0.9n\)
values of \(u\) satisfy \(u,pu\in S\) and
\(d_H(pL_u,L_{pu})\le0.01\). Hence \([p]i(u)=i(pu)\).
The ordered pair on the right and at the input determines \([p]\),
so \(0.9n|\Gamma|\le |S|^2\). Every element outside \(i(S)\)
has at least \(2|S|-|\Gamma|\ge0.8n\) representations as a product
of two elements of \(i(S)\). Only \(O(\delta)n^2\) such pairs can
give a missing product. This proves the order estimate.
\end{proof}

\subsection{Four tables on a quadrangle}\label{four}
Choose noncollinear \(A,B,C\), an interior point \(D\) of the side
\(AB\) and an interior point \(J\) of \(BC\). Here interior means
distinct from the two vertices. Put \(T=DC\cap AJ\).
For independent uniform core letters \(a,b,c\) the four tables give
\begin{equation}\label{assoc}
                 h(f(a,b),c)=u(a,g(b,c))
\end{equation}
with error \(O(\eps)\), including all table membership tests.
Indeed on the actual triangle the two inner outputs read \(D,J\)
and both outer outputs read \(T\). Apply Section~\ref{cores}.

To apply Lemma~\ref{latin}, identify the six alphabets by fixing
one argument at a time.
By averaging, choose \(a_0,c_0\) so the error in \eqref{assoc}
including membership is \(O(\eps)\) when fixing either anchor
or both. Identify the alphabets at \(D,J\) with that at \(B\)
using completions of \(f(a_0,-),g(-,c_0)\), and identify the
one at \(T\) with it using \(h(-,c_0)\). The required slices
are dense by the anchor conditions. At both anchors we now have
\(u(a_0,b)=b\) with error \(O(\eps)\). Using just \(a_0\) gives
\(h(b,c)=g(b,c)\), and just \(c_0\) gives \(u(a,b)=f(a,b)\),
each with error \(O(\eps)\). Substituting these identities gives
\[
                   g(f(a,b),c)=f(a,g(b,c))
\]
with the same order of error, since each inner output is close to
uniform in variation and independent of the unused input.
Choose \(b_0\) with small conditional error and small fractions of
holes in the two inner slices. Use completions of \(f(-,b_0)\)
and \(g(b_0,-)\) to identify \(A,C\) with \(B\).
At \(b=b_0\) we obtain \(g(a,c)=f(a,c)\) with error \(O(\eps)\).
The displayed equation now gives approximate associativity of \(f\).

Lemma~\ref{latin} gives a common group \(\Gamma\) and charts at the
six points. Writing a point name also for its reading, we have
\begin{equation}\label{abc}
                    D=ab,\qquad J=bc,\qquad T=abc
\end{equation}
on the actual variables with error \(O(\eps)\). Each chart covers
all but \(O(\eps)\) of the uniform mass at either end. We may
adjust other core alphabets to size \(|\Gamma|\) by deleting or
padding a relative \(O(\eps)\) of the letters. Dummy letters never
belong to final chart domains. An actual deletion costs \(O(\eps)\)
probability by \eqref{change}. A table loses at most \(O(\eps)\)
of its density since its pair projections are injective. For
each pair or noncollinear triangle we may therefore transfer
error estimates of order \(\eps\) in either direction between
actual readings and independent uniform group variables.

\subsection{Commutativity}
Let \(F=AC\cap BT\). The two predictions of \(F\) give
\[
                    U(a,c)=W(b,abc)
\]
with error \(O(\eps)\) under uniform independent \(a,b,c\).
Choose \(b_0\) with small conditional error and a dense row
\(W(b_0,-)\), and complete that row to a permutation \(R\).
Then \(U(a,c)=R(ab_0c)\) with error \(O(\eps)\).
Changing variables to \(t=abc\) gives independent uniform
\(a,b,t\) and
\[
             R(ab_0b^{-1}a^{-1}t)=W(b,t)
\]
with error \(O(\eps)\). Compare two independent choices \(a,a'\)
at fixed \(b,t\). Injectivity implies that \(a'^{-1}a\) commutes
with \(b_0b^{-1}\) with probability \(1-O(\eps)\). These elements
are independent uniform. In a nonabelian finite group at most half
the elements are central and each noncentral element has centralizer
of size at most half the group. The commuting probability would
be at most \(3/4\). Thus \(\Gamma\) is abelian.

Write this group as \(V\), additively. Applying \(R^{-1}\) and
subtracting \(b_0\) gives the reading \(F=a+c\) with error
\(O(\eps)\). Together with \eqref{abc} we have all three side
sums and the triple sum.

\section{The field of slopes}\label{field}
\subsection{Two changes of coordinates}
\begin{lemma}\label{pexider}
Let \(P,Q,R:V\to W\) be maps between finite abelian groups.
Suppose \(R(x+y)=P(x)+Q(y)\) fails with probability
\(\rho\le0.03\) on independent uniform inputs. For a common
homomorphism \(B\) and constants \(p,q\),
\[
 P(x)=Bx+p,\qquad Q(y)=By+q,\qquad R(z)=Bz+p+q
\]
with respective uniform errors at most \(2\rho,2\rho,5\rho\).
If one of the maps restricts to a bijection between subsets
of relative sizes at least \(9/10\) in both groups, \(B\) is
an isomorphism.
\end{lemma}
\begin{proof}
For each \(s\) compare the equations at \((x+s,y)\) and
\((x,y+s)\). The two independent increments of \(P,Q\) agree
with probability at least \(1-2\rho\), so each has an atom of
at least this mass. The atoms coincide since otherwise agreement
has probability at most \(4\rho\). Denote the common value by
\(Bs\). Telescoping three increments at a random base point proves
\(B(s+t)=Bs+Bt\) for each pair, since \(6\rho<1\). Averaging
over \(s\) makes the base and endpoint independent. Thus each
of \(P-B,Q-B\) is constant up to error \(2\rho\), by bounding
collision probability by the largest mass. The original equation
gives the bound for \(R\). In the last assertion the affine map
is injective on more than half the domain and hits more than half
the codomain. A nontrivial kernel or a proper image precludes this.
\end{proof}

\begin{lemma}\label{side}
On independent uniform \(a,b,c\in V\) suppose three dense partial
Latin tables with alphabets of size \(|V|\) satisfy
\begin{equation}\label{sideeq}
              U(a,b+c)=W(X(a,b),c)
\end{equation}
with error \(O(\eps)\), including membership. After a permutation of
the output alphabet of \(X\) we have \(X(a,b)=\psi(a)+b\) with
error \(O(\eps)\) for some permutation \(\psi\) of \(V\).
\end{lemma}
\begin{proof}
Fix a good slice \(c_0\) of \eqref{sideeq} and complete \(W(-,c_0)\)
to a permutation \(R\) on its good cells. The latter have density
\(1-O(\eps)\) since \(X(a,b)\) is close to uniform. With
\(u=b+c_0,\ t=c-c_0\) we obtain
\[
              U(a,u+t)=W(R^{-1}U(a,u),c_0+t)
\]
with error \(O(\eps)\). Choose \(a_0\) for which this holds with
that error and \(U(a_0,-)\) agrees with a permutation \(S\) up
to that error. Thus \(W(R^{-1}S(u),c_0+t)=S(u+t)\) except on
\(O(\eps)\) of the pairs. Substitute \(S^{-1}U(a,u)\) for \(u\)
in this last identity. Its law is close to uniform independently
of \(t\), and we get
\[
        S^{-1}U(a,u+t)-(u+t)=S^{-1}U(a,u)-u
\]
with error \(O(\eps)\). Conditional on \(a\), the two arguments
are independent uniform. Taking a mode for each \(a\) gives
\(S^{-1}U(a,u)=\psi(a)+u\) with mean error \(O(\eps)\).
Fix a column \(u\) with both this error and the proportion of holes
\(O(\eps)\). It shows that \(\psi\) is injective off an exceptional
fraction \(O(\eps)\), so we can complete it to a permutation.
Use \eqref{sideeq} at \(c_0\) with chart \(S^{-1}R-c_0\).
\end{proof}

\subsection{Recovering all three sides}
Take an interior point \(X\) of \(AB\). The two lines at \(CX\cap AJ\)
give Lemma~\ref{side} since \(J=b+c\). Interchanging \(a,b\) and
using \(F=a+c\) gives a second application at \(CX\cap BF\).
Thus the same observed letter has readings \(\psi(a)+b\) and
\(a+\xi(b)\) up to error \(O(\eps)\). The chart change satisfies
\(R(x+b)=\psi^{-1}(x)+\xi(b)\) to the same accuracy. By
Lemma~\ref{pexider}, after removing a constant we have a reading
\(a+Lb\) with \(L\) an additive automorphism. Similarly write the
other sides as \(a+Mc,\ b+Nc\). The sets of operators on the three
side interiors each contain the identity by the chosen side sums.

Distinct points on a side have operators with invertible difference,
including the zero operator at the first vertex. Otherwise the pair
\((a+Lb,a+L'b)\) would lie in a proper subgroup of \(V^2\).
The observed pair would lie there with probability \(1-O(\eps)\),
incompatible by \eqref{change} with the product uniform measure
which gives it mass at most \(1/2\). Thus each side is finite.
An off-side point is determined by projections onto two sides, so
the plane is finite as well.

\subsection{Multiplication and subtraction}
Choose interior \(X=a+Lb\) on \(AB\) and \(Y=b+Nc\) on \(BC\).
The lines \(CX,AY\) meet off the three sides at \(P\).
The equation \(U(a,b+Nc)=W(a+Lb,c)\) holds with error \(O(\eps)\).
On a good slice \(c=c_0\), complete the last column to a permutation
\(R\). Substituting \(y=b+Nc_0\) gives
\(U(a,y)=R(a+Ly-LNc_0)\) with error \(O(\eps)\) on uniform pairs.
Hence \(R^{-1}+LNc_0\) makes \(P\) read \(a+Lb+LNc\).
Let \(BP\cap AC\) have operator \(M\). Prediction of \(P\) from
\(b,a+Mc\) forces
\begin{equation}\label{product}
                            M=LN.
\end{equation}
Indeed, conditional on those two inputs in the uniform model,
\(c\) is free and the remaining uncertainty is uniform on a coset
of \(\im(LN-M)\). A nonzero image allows prediction with
probability at most \(1/2\). Inverting charts on their domains
and using \eqref{change} transfers the actual predictor.

Conversely one may specify any two of the three interior projections,
by intersecting the two corresponding lines from vertices.
Taking \(L=I\) and \(N=I\) in turn in \eqref{product} therefore
identifies all three operator sets. Write their common value as
\(\mathcal S\). It is closed under products and contains inverses
by finiteness. Put \(R_0=\mathcal S\cup\{0\}\).
For \(M,M'\in R_0\) take the points with readings
\[
                    a+b+Mc,\qquad a+M'c.
\]
Their projections from \(C\) to \(AB\) differ, so their joining
line meets \(BC\) away from \(C\), say at \(b+Nc\), allowing
\(N=0\). Conditional on the displayed readings, \(c\) remains
uniform. Predictability as above gives \(N=M-M'\). This proves
that \(R_0\) is a finite division subring of \(\End(V)\).

We recall the class equation proof that this ring is a field.
Let its centre have size \(s\) and the ring size \(s^m\).
The centralizer of a noncentral element is a division subring
of order \(s^d\), where \(d\) is a proper divisor of \(m\) by
the dimension formula. The multiplicative class equation gives
\[
             s^m-1=s-1+\sum_i\frac{s^m-1}{s^{d_i}-1}.
\]
If \(m>1\), the cyclotomic factor \(\Phi_m(s)\) divides the left
side and each summand, by factorization into primitive roots
(the factors are integral by induction and monic division).
Yet \(|\Phi_m(s)|=\prod_{\zeta}|s-\zeta|>s-1\), since no primitive
root here equals one. This contradicts divisibility of \(s-1\).

\begin{proof}[Conclusion of Theorem~\ref{plane}]
Put \(k=R_0\), acting on \(V\). The projections from \(B,C\)
and the remaining side give a bijection with the vectors
\[
 (1,L,M),\qquad (0,1,N),\qquad (0,0,1),\qquad L,M,N\in k.
\]
The readings agree pointwise up to error \(O(\eps)\) with the
indicated linear combinations of \(a,b,c\). Independent coefficient
vectors on a collinear triple would make prediction impossible on
the uniform product. Dependent vectors on a noncollinear triple
would force a relation of probability at most \(1/|V|\) under its
uniform product. The transfers of Section~\ref{cores} exclude both.
Take the map with values \(a,b,c\) on the basis, extending charts
on exceptional letters. The triangle law gives \eqref{local}.

If coordinates were supplied, take the three basis points and the
two prescribed sums for \(D,J\). At slopes \(l,n\) the geometric
intersection in \eqref{product} has slope \(ln\).
Putting \(l=1\) or \(n=1\) identifies the assignments at each
slope, and the subtraction construction gives the operator at
\(m-m'\). This is a unital representation of the supplied field.
Thus all formulas hold in its given coordinates. Scaling a chart
scales its representative.
\end{proof}

\section{The subplane determined by a frame}\label{subplane}

\subsection{Intersections and small alphabets}
For a positive integer \(m\) put
\[
        d_m(P)=1-\max_{|S|\le m}\Pr\{X_P\in S\}.
\]
Suppose the readings at \(A,B,C\) are within squared Hellinger
distance \(u\) of independent uniforms on \(m\) letters each.
We allow extra letters of probability zero. If \(P,Q,R\) are
noncollinear, their joint law is within squared distance
\[
              O(u+\eps+d_m(P)+d_m(Q)+d_m(R))
\]
of uniform on the product of their three maximizing sets, padded
to size \(m\). Indeed, use the two maps between triangles in
Section~\ref{cores}, counting exits from these sets as failures.
The inverse map may use any intermediate readings, since the
prediction hypothesis holds throughout the ambient plane.

Suppose two distinct lines \(PQ,RS\) meet at \(U\). Then
\begin{equation}\label{meet}
 d_m(U)=O\big(u+\eps+d_m(P)+d_m(Q)+d_m(R)+d_m(S)\big).
\end{equation}
We may assume \(U\) differs from all four points. In the triangle
\(P,Q,R\) predict \(U\) from \(P,Q\). Under the product law this
prediction is independent of \(R\). Coupling and projection
therefore put the law of \((X_U,X_R)\) within the stated order
in squared distance of the product of its marginals. Now predict
\(U\) from \(R,S\). At each fixed reading of \(R\), the outputs
from the chosen \(m\) letters at \(S\) form a set of size at most
\(m\). The chance of missing this set under the actual pair law
is at most \(\eps+d_m(S)\). Transfer to the product by
\eqref{change} and take a good slice of \(R\). This proves
\eqref{meet}.

Apply the mass comparison of Section~\ref{cores} on \(A,B,D\)
and \(B,C,J\). All pair tests there follow from the four specified
pairs and projection of the triangle test. The common point \(B\)
allows the same reference mass on both triples, and trimming gives
one size \(m\) on the five points. Thus \(u=O(\eps)\).
If \(m=1\), predicting from \(A,B,C\) gives concentration at every
point. Otherwise apply \eqref{meet} first to \(T=DC\cap AJ\)
and then to \(F=AC\cap BT\). All seven points now have
\(d_m=O(\eps)\). Their pairs are close to independent core uniforms
by the triangle comparison, completing a pair by a frame point
off its line. Hence their trimmed tables have the density used in
Section~\ref{group}. That section gives the abelian group \(V\)
and the readings \(a,b,c,a+b,b+c,a+c,a+b+c\). With \(n=|V|\)
we have \(n=m(1+O(\eps))\). We can use \eqref{meet} with \(n\)
in place of \(m\) and \(u=O(\eps)\), by padding or trimming
the three uniform sets.

\subsection{Partitions preserved by translations}
\begin{lemma}\label{partition}
Let \(G\) be a finite group and \(f:G\to S\) a function.
Suppose there are functions \(T_t:S\to S\) such that,
for independent uniform \(x,t\in G\),
\[
                  \Pr\{f(xt)\ne T_t(f(x))\}\le\delta .
\]
For sufficiently small \(\delta\) there is a subgroup \(K\le G\)
such that \(f(x)\) and \(Kx\) determine each other with error
\(O(\delta)\) by a partial bijection. Moreover
\[
         K=\{h:\Pr_x(f(hx)=f(x))>1/2\}.
\]
\end{lemma}
\begin{proof}
Right translations commute with left multiplication. For fixed
\(h\) write \(p_h=\Pr_x(f(hx)=f(x))\). The equality tests at
\(x\) and \(xt\) for this \(h\) are independent. Success at \(x\)
forces success at \(xt\) unless one of the two translations
fails. Hence \(p_h(1-p_h)\le2\delta\). Each \(p_h\) is at most
\(4\delta\) or at least \(1-4\delta\). The latter shifts form a
subgroup by composing two equalities and using \(p_{h^{-1}}=p_h\).

Averaging over \(h\in K\) gives agreement at two independent
points of a uniform coset with probability at least \(1-4\delta\).
The mode on each coset predicts \(f\) with this accuracy.
For the reverse prediction draw \(x\) uniformly, then \(y\)
uniformly from the fibre of \(f(x)\). Both marginals are uniform.
After an independent uniform translation \(t\), the two outputs
agree with probability at least \(1-2\delta\). Conditional on
\(x,y\) this probability is \(p_{yx^{-1}}\). Thus
\(\Pr(yx^{-1}\notin K)\le2\delta/(1-4\delta)\).
Taking a modal coset in each fibre gives the reverse prediction.
Keep the pairs on which the two rules are mutual inverses.
\end{proof}

\subsection{The gap on a side}
For an interior point \(X\) on \(AB\) let \(f(a,b)\) predict its
original letter from the two frame readings. On uniform \(a,b\)
either argument can be recovered from \(f(a,b)\) and the other
argument with error \(O(\eps)\). This follows by composing the
forward and reverse line predictions on the actual readings and
using \eqref{change}.

Put \(Y=CX\cap AJ\). There are functions \(U,W,H\) such that
on independent uniform \(a,b,c\)
\[
 U(a,b+c)=W(f(a,b),c),\qquad H(U(a,b+c),c)=f(a,b)
\]
with error \(O(\eps)\). The first two functions predict the
letter at \(Y\), and the last recovers \(X\) on \(CY\).
For any fixed \(t\in V\), apply the second identity at
\((a,b+t,c-t)\) and the first at \((a,b,c)\). This gives
\[
               f(a,b+t)=H(W(f(a,b),c),c-t)
\]
with error \(O(\eps)\). Fix a good \(c\) for this \(t\).
The intersection \(CX\cap BF\) gives translations of \(a\)
in exactly the same way, using \(a+c\). Composing the two
rules verifies Lemma~\ref{partition} on \(G=V^2\).

The subgroup \(K\) meets each coordinate axis trivially. For
example, equality at a nonzero shift of \(b\) contradicts
recovery of \(b\) at both inputs except on a set of probability
\(O(\eps)\). Thus both projections of \(K\) are injective.
Either \(|K|=n\), or \(|K|\le n/2\) by the subgroup index.
In the first case \(K=\{(-Lb,b):b\in V\}\) for an additive
automorphism \(L\), and the quotient chart reads \(a+Lb\).
In the second case any \(n\) letters cover at most half the
uniform cosets, apart from the decoding error. Transferring
the bounds back to the actual law gives the dichotomy
\begin{equation}\label{sidegap}
         d_n(X)=O(\eps)\qquad\text{or}\qquad
         d_n(X)\ge 1/2-O(\sqrt\eps).
\end{equation}
Here the lower bound uses \(\TV\le h\), by Cauchy--Schwarz,
and the upper bound uses \eqref{change}. Permuting the frame
vertices gives the same conclusion on all three sides.

\subsection{Closure under intersections}
Choose a sufficiently small absolute \(\kappa>0\) and put
\(\Pi_0=\{P:d_n(P)\le\kappa\}\). Every member has
\(d_n(P)=O(\eps)\). For a point off the sides, project from
\(C\) onto \(AB\) and from \(B\) onto \(AC\). By \eqref{meet}
both projections have deficit \(O(\kappa+\eps)\), which we
take smaller than \(1/3\). By \eqref{sidegap} both deficits are
\(O(\eps)\). Intersecting the two projecting lines gives the
assertion by \eqref{meet} again. The resulting constant is uniform
over the set. Thus every intersection of two distinct joins of
members has deficit \(O(\eps)<\kappa\). The set contains the
quadrangle \(A,B,C,T\), so it is a subplane.

If \(P\) is interior to \(AB\) and its independence error with
\(A\) is at most \(\kappa\), the slice argument of \eqref{meet}
applied to the prediction from \(A,B\) gives
\(d_n(P)=O(\kappa+\eps)\). Again \eqref{sidegap} gives membership.
Every pair in the subplane extends to a triangle there. The
triangle comparison now gives the pair tests with error \(O(\eps)\).
Apply Section~\ref{field} within the subplane, retaining the group
and frame already constructed. This proves the reconstruction
with output size \(n\).

\subsection{Choosing the additional pairs}
\begin{proof}[Conclusion of Theorem~\ref{sparse}]
Here is an incidence argument for the finite case. Label the
points of \(AB\setminus\{B\}\) by a set \(K\), writing \(X_0=A\)
and \(X_1=D\). Transfer the labels to \(AC\) and \(BC\) by
\[
 Y_t= B(CX_t\cap AJ)\cap AC,\quad
 Q(s,t)=CX_s\cap BY_t,\quad Z_t=AQ(1,t)\cap BC .
\]
Each transfer is a composition of two perspectivities. For the
first the centres are \(C,B\), and for the second, from \(Y_t\)
via \(Q(1,t)\) to \(Z_t\), they are \(B,A\). The omitted point
\(B\) corresponds to \(C\) on the other two sides.
In particular \(Y_0=A,\ Z_0=B,\ Z_1=J\).
The \(Q(s,t)\) are all points off \(BC\). Define \(T\) by
\[
               Q(s,T(s,m,b))= CX_s\cap Y_b Z_m .
\]
In a field plane with the chosen frame normalized as in
Section~\ref{field}, the coordinates of \(X_s,Y_t,Z_t,Q(s,t)\)
are \((1,s,0),(1,0,t),(0,1,t),(1,s,t)\), respectively.
Thus \(T(s,m,b)=sm+b\).

Suppose every three labels, allowing repetitions, occur together
in some finite field subplane containing the frame. On \(K\) put
\(sm=T(s,m,0)\) and \(s+b=T(s,1,b)\). Each such subplane is
closed under these constructions. Its labels form a field with
the specified zero and one, since a projective change of basis
normalizes the three vertices and the two side points. All field
identities in at most three variables therefore hold on \(K\),
and inverses for individual elements exist in their subplanes.
The same argument gives \(T(s,m,b)=sm+b\) everywhere. This
coordinatizes the plane over \(K\). Indeed the lines other than
\(BC\) are the verticals \(CX_s\) and the lines \(Y_bZ_m\).

Consequently if the plane is not a field plane some list of at
most three labels cannot occur together in such a subplane.
Testing their points against \(A\) forces concentration, since
otherwise \(\Pi_0\) contains them. The label zero can be omitted.
For a finite field plane take one label generating the field.
Such a label exists since the multiplicative group is cyclic
(its exponent is attained by combining elements of prime-power
orders, and the root bound forces the exponent to be its order).
Any subplane containing the frame and this label contains all
labels by addition and multiplication, hence every point by the
displayed constructions.
\end{proof}

A proper subplane can occur even at zero error. Let \(k\subsetneq K\)
be finite fields and let \(a,b,c\) be independent uniform elements
of \(k\). At \(P=[v]\) in \(\PG(2,K)\) observe
\(v_1a+v_2b+v_3c\) in \(K\), using one representative per point.
All line predictions are exact. Use the standard frame over \(k\).
The reading is uniform on the \(k\)-span of the three coefficients.
That span has dimension one precisely on \(\PG(2,k)\). Elsewhere
any \(|k|\) letters carry mass at most \(1/|k|\).

\section{Alignment in arbitrary dimension}\label{align}

\subsection{Correction of a homogeneous function}
The derivative-mode correction from linearity testing
\cite{BLR,BCPLR} preserves homogeneity and gives a separate
error estimate at each vector.

\begin{lemma}\label{decode}
Let \(f:k^r\to V\) be homogeneous, with \(f(0)=0\), and let
\(\rho\) be its fraction of failed additive tests on uniform
independent vectors. For \(\rho<1/10\) the rule
\[
           L(v)=\mode_{u\in k^r}\big(f(v+u)-f(u)\big)
\]
defines a linear map. At any \(v\) where \(f(v)\ne L(v)\),
at least half the tests with first argument \(v\) fail.
\end{lemma}
\begin{proof}
Compare increments based at \(u,u+w\) for independent uniform
\(u,w\), using the tests at \((v+u,w),(u,w)\). The two increments
are independent and agree with probability at least \(1-2\rho\),
so the mode is unique with mass at least \(1-2\rho\).
Telescoping three increments gives additivity since \(6\rho<1\).
Homogeneity follows by changing \(u\) to \(tu\) for \(t\ne0\).
The mode bound gives the last assertion.
\end{proof}

For a random homogeneous function, take \(L=0\) on the outcomes
with \(\rho\ge1/10\). For each fixed \(v\) we obtain
\begin{equation}\label{decoder}
 \Pr\{f(v)\ne L(v)\}\le
       10\E\rho+2\E_u\Pr\{f(v+u)\ne f(v)+f(u)\}.
\end{equation}
For maps between finite abelian groups the increment argument
alone gives the mode bound and additivity.

\subsection{Comparison on a common line}
\begin{proof}[Proof of Theorem~\ref{rank}]
Write \(e\) for a representative of \(E\). Use the same cores at
all points as in Section~\ref{cores}. If their common size exceeds
one, the proof of Theorem~\ref{plane} in fixed coordinates on
each plane \(\pi\) through \(E\) gives a space \(V_\pi\) of
size \(n(1+O(\eps))\). Denote its chart readings by \(f^\pi_v\)
at the point \([v]\). Extend them on exceptional letters and scale
them so \(f^\pi_{tv}=t f^\pi_v\), with \(f^\pi_0=0\).

On two planes sharing the line spanned by \(e,v\), compare the
charts at \(e,v,e+v\). Going through the common observed letter
gives partial bijections covering all but \(O(\eps)\) of the
uniform mass at both ends. The two readings at \(e,v\) in the
first plane are close in squared Hellinger distance to independent
uniforms. The sum identity holds with error \(O(\eps)\) in both
planes. By \eqref{change} and Lemma~\ref{pexider} the three
changes are affine up to error \(O(\eps)\), with a common additive
isomorphism \(B\). Any two affine maps agreeing on more than half
a finite group are equal. Comparing instead at \(te,v,te+v\)
therefore gives the same linear part by uniqueness at \(v\).
At \(te\) homogeneity gives \(x\mapsto tB(t^{-1}x)\).
This proves \(k\)-linearity separately for every \(t\ne0\).

Fix a reference plane with output \(V\). Two planes through \(E\)
can be linked by at most two common-line comparisons. If their
intersection is just \(E\), span an intermediate plane by \(e\)
and a further vector from each. Transport the readings of every
plane into \(V\) by the linear parts so its reading at \(e\) agrees
with the reference up to a constant with error \(O(\eps)\).
The direct comparison between two transported planes sharing a line
now has identity linear part by uniqueness at \(e\). Hence readings
at each common point differ by a constant up to error \(O(\eps)\).

Choose at every point a chart from one plane through it and \(E\),
with homogeneous extensions \(f_v\). For any pair \(v,w\), use a
plane containing \(e,v,w\), enlarging their span if necessary.
Comparison of the three readings with its linear model gives a
unique constant \(c(v,w)\) such that
\[
             f_v+f_w-f_{v+w}=c(v,w)
\]
with error \(O(\eps)\).

\emph{Removing the translations.}
For each triple \(v,w,u\) the four equations for the two bracketings
hold together with positive probability. Hence, exactly,
\[
 c(v,w)+c(v+w,u)=c(w,u)+c(v,w+u).
\]
Also \(c\) is symmetric, \(c(0,v)=0\), \(c(tv,tw)=tc(v,w)\)
and \(c(sv,tv)=0\) by homogeneity. The operations
\[
 (v,x)+(w,y)=(v+w,x+y+c(v,w)),\qquad t(v,x)=(tv,tx)
\]
therefore make \(k^r\times V\) a vector space. The displayed
identity gives associativity, the inverse is \((-v,-x)\), and
the two scalar identities give the distributive laws. Split the
projection to \(k^r\) by lifting a basis. The section \((v,b_v)\)
satisfies \(b_{v+w}=b_v+b_w+c(v,w)\) and \(b_{tv}=tb_v\).
Thus \(g_v=f_v+b_v\) is homogeneous and
\(\sup_{v,w}\Pr\{g_v+g_w\ne g_{v+w}\}=O(\eps)\).

In \eqref{decoder} both terms are \(O(\eps)\) for every \(v\).
Adding the chart exit probability gives the pointwise bound.
On each plane through \(E\) use the three evaluations at its
independent triangle. Their charts give the uniform product up
to squared Hellinger error \(O(\eps)\), and their coupling to
\(L\) costs \(O(\eps)\). On a full basis the coupling costs
\(O(r\eps)\), and the product inequality and the independence
hypothesis give the last assertion.
\end{proof}

\subsection{Entropy and sharpness}\label{examples}
\begin{cor}\label{entropy}
Suppose for some \(s\in\mathbb R\) and every set of points of
size one, two or three on a projective plane,
\[
             |H(X_S)-s\rank(S)|\le\delta ,
\]
where the rank of a distinct pair is two and that of a triple
is two on a line and three otherwise. Use nats. If one point has
maximum atom at most \(1/2\) and \(\delta\) is sufficiently small
absolutely, the plane is finite Desarguesian and \eqref{local}
holds with error \(O(\delta)\). Thus every non-Desarguesian plane
has an absolute positive lower bound for this approximation error
under the same atom hypothesis.
\end{cor}
\begin{proof}
The pair mutual informations are at most \(3\delta\), the total
correlation of a noncollinear triple at most \(4\delta\), and each
collinear conditional entropy at most \(2\delta\).
Relative entropy dominates \(h^2\) by applying
\(-\log t\ge1-t\) to the square root likelihood ratio.
The error of a modal predictor is bounded by conditional entropy
since \(1-\max p\le-\log\max p\le H(p)\). Apply
Theorem~\ref{plane}. The atom hypothesis excludes concentration.
\end{proof}

It suffices to bound total correlation on one triangle in the
plane, or one per plane through \(E\) in Theorem~\ref{rank}.
For uniform alphabets of size \(n\ge2\), the chart sizes imply
\(|n-|k|^d|=O(\delta)n\) for a positive integer \(d\).

If a plane contains a failure of Desargues' theorem and \(s>0\),
the entropy inequalities of Corollary~\ref{entropy} imply
\(\delta\ge c s\) for an absolute
\(c>0\). Indeed, restrict to the centre, the two perspective
triangles and the three noncollinear intersections of corresponding
sides. The rank vector of these at most ten points lies outside the closed cone of
almost entropic vectors by \cite[Theorem 18 and Remark 19]{Yashfe}.
There are only finitely many possible rank vectors on these
labelled sets, so their distances from the respective cones have
a positive minimum among violations. For any subset of the
configuration take a basis. Each further point is obtained by at
most two line predictions from the basis, possibly through an
auxiliary point of the ambient plane. By the chain rule its
conditional entropy given the basis is at most \(4\delta\).
Thus the full entropy vector divided by \(s\) lies within
\(29\delta/s\) of the rank vector in sup norm. Indeed a rank-three
subset has at most seven further points, and a rank-two subset
needs only one prediction for each further point. This gives
the bound.

Concentration occurs at arbitrarily large entropy scales. Take
an event of probability \(u\). Outside it all readings are constant.
On the event use disjoint letters and the uniform linear model
with output \(k^m\). For any nonempty set \(S\) of points,
\[
       H(X_S)=H_{\rm bin}(u)+um\log|k|\rank(S).
\]
Taking \(u\to0\) and \(um\to\infty\) sends the additive error
to zero and the scale to infinity.

To see sharpness of the pointwise order, flip one designated bit of
the uniform Fano model independently with probability \(u<1/2\).
Every pair and noncollinear triple remains exactly independent.
Each line prediction has error at most \(u\), and on a line through
the changed point prediction of that point has error at least \(u\).
If all three charts were correct with individual error at most
\(\alpha\), inversion and the line equation would give \(u\le3\alpha\).

Alternatively bias one basis bit by \(t\) away from \(1/2\) and
retain all linear equations. The tests hold with \(\eps=O(t^2)\)
by projection and the product bound. At such accuracy a nontrivial
model must use full two-letter charts for small \(t\). Its marginal
at that point differs from uniform in variation by at least
\(|t|-O(t^2)\). Thus the sharp order in total variation is
\(\sqrt\eps\), with the upper bound given by \(\TV\le h\).

Finally, in a binary scalar linear word flip one uniformly chosen
point out of \(N\). All tests have errors \(O(1/N)\). The changed
word is nonlinear on every outcome since distinct linear words
differ on at least half the points.

\section{Averaged incidence tests}\label{averages}
Let the incidence structure now be a given \(\PG(r-1,k)\).
Write \(\E_{\rm col}\) and \(\E_{\rm noncol}\) for averages over
uniform ordered triples of distinct points of the indicated type.

\begin{theorem}\label{average}
Suppose \(r\ge3\) and
\begin{equation}\label{avgtests}
 \begin{split}
 \E_{\rm col}\,e(X_R\mid X_P,X_Q)&\le\eps,\\
 \E_{\rm noncol}\,h^2\big(\Law(X_P,X_Q,X_R),
        \Law(X_P)\otimes\Law(X_Q)\otimes\Law(X_R)\big)&\le\eps .
 \end{split}
\end{equation}
For sufficiently small \(\eps\) there are a single finite-dimensional
\(k\)-space \(V\), possibly zero, partial bijective charts and a
random linear map \(L:k^r\to V\) satisfying
\begin{equation}\label{avgconcl}
 \begin{split}
 \E_P\left[\Pr\{X_P\notin\dom\phi_P\}
       +1-\frac{|\im\phi_P|}{|V|}
       +\Pr\{\phi_P(X_P)\ne L(v_P)\}\right]&=O(\eps),\\
 \E_{\pi}h^2\big(\Law(L|_\pi),U_{\Hom_k(\pi,V)}\big)&=O(\eps).
 \end{split}
\end{equation}
Here \(P\) is a uniform point and \(\pi\) a uniform vector
subspace of dimension three. The mean squared Hellinger distance
of the extended readings from \(U_V\) is \(O(\eps)\).
In particular \(V\ne0\) if the mean of \(1-\max_x\Pr(X_P=x)\)
exceeds a sufficiently large absolute multiple of \(\eps\).
\end{theorem}

\subsection{Reconstruction in a plane with unreliable slopes}
Start with \(r=3\). Assign each pair its independence error, each
collinear triple the sum of its three prediction errors, and each
noncollinear triple its independence error. Their means are bounded
by \(\eps,3\eps,\eps\). For pairs this follows by completing to
a noncollinear triple and projecting.

Choose a uniform ordered vector basis as frame. The expected total
cost of any fixed list of \(b\) tests written in frame coordinates
is at most \(3b\eps\). The linear group is transitive on each
configuration type, including ordered triples of distinct points on
a projective line. Each construction below uses a bounded number
of tests. For total cost \(d\) below a fixed threshold the preceding
arguments give error \(O(d)\). At or above the threshold a unit
failure costs \(O(d)\). Fix each object from its own list before
testing its relations to the other objects.

\begin{enumerate}
\item Use \(A,B,D\) of Section~\ref{four} and its pair tests to
choose \(\lambda\) at \(A\) and a core of size \(n\) there.
For each other point \(P\) use \(A,P\) and a fixed third point
on their line in frame coordinates, including the three pair costs.
The comparison through \(\lambda\) in Section~\ref{cores} gives
its core and the size estimate. Trim or pad to \(n\), excluding
dummy letters from charts. When the cost is large, use any padded
set of size \(n\). Each table needed below includes the costs for
its vertices, the corresponding triple and its pairs.
\item Use the four tables of \eqref{assoc}, the two tables at
\(AC\cap BT\), and the independence test on \(A,B,C\).
The resulting list gives an abelian group \(V\), frame charts and
the three side sums. If this list is too costly assign unit loss
and default to the zero space. When it succeeds but \(n=1\),
use the zero space with the single-letter charts from the first
step. In that case the losses are controlled by the individual
point lists.
\item For each nonzero slope use the two intersections of
Section~\ref{field} giving the side chart, with two tables each
and the frame list. Take the prescribed side sums at slope one
and the vertex at slope zero. Use zero operators and empty charts
as defaults on failed constructions. For any fixed nonzero \(l,n'\)
take the two tables at \(CX\cap AY\), the third prediction from
\(B,BP\cap AC\), and the side lists at \(l,n',ln'\). These give
the product test and the chart at \((1,l,ln')\). Each off-side point
has a unique such pair.
\item Identify the three assignments at slope \(s\ne0\) by the
product tests at \((s,1),(1,s)\). Denote the \(AB\) assignment by
\(B_s\), with \(B_0=0\). Testing \(B_s B_t=B_{st}\) now requires
only the product test and identifications at these slopes.
For \(B_s-B_t=B_{s-t}\) use the three readings at
\((1,1,s),(1,0,t),(0,1,s-t)\) and the prediction on their line.
The latter test includes the zero slopes.
\end{enumerate}

Each list has bounded length. Count a failed frame by a unit
loss. For a successful frame sum the squared Hellinger error
of the frame triple from uniform,
the mean chart domain and image losses and disagreement with
the formulas \(a+B_l b+B_m c,\ b+B_n c,\ c\), the fraction of
nonzero slopes missing an automorphism, and the fractions of failed
product and subtraction identities. For \(n=1\) use only the chart
losses. For each specified slope or pair of slopes the corresponding
loss has expectation \(O(\eps)\) over the frame. Averaging over
slopes gives a frame with total loss \(O(\eps)\).

In the nonzero case the subtraction test is the addition test
under a change of variables. Apply the additive version of
Lemma~\ref{decode} to \(s\mapsto B_s\) into \(\End(V)\).
The resulting additive \(s\mapsto D_s\) agrees with \(B_s\)
on \(1-O(\eps)\) of the field. Thus \(D_{st}=D_sD_t\) fails on
only \(O(\eps)\) of the pairs, since a product of independent
uniform nonzero scalars is uniform nonzero and both assignments
vanish at zero. The difference is biadditive. If nonzero, it is
nonzero on at least \(1/4\) of the pairs by applying the proper
kernel bound twice. Hence multiplication is exact. Some \(D_s\)
is an automorphism, giving \(D_1=I\). This makes \(V\) a \(k\)-space.
Changing to \(D\) affects only \(O(\eps)\) of the point formulas,
since the free slopes in each coordinate list are uniform.
Evaluation on the frame triple now gives \eqref{avgconcl} in a
plane. The marginal bound follows by projection and coupling.
For a plane with large original average error we may always take
empty charts into the zero space and bound the losses by a constant
times its error.

\subsection{Alignment of an incomplete family of planes}
Apply the plane result to each plane with its own mean errors.
A uniform plane followed by a uniform triple of either type gives
a uniform triple of that type. For local output space \(V_\pi\),
map \(L_\pi\) and homogeneous chart readings \(f_v^\pi\), let
\(d_\pi(P)\) be the sum of the three point losses in
\eqref{avgconcl} and let \(a_\pi\) be the squared distance of
the local map law from uniform. Thus
\(\E_{\pi,P\in\pi}(a_\pi+d_\pi(P))=O(\eps)\).
Select \(E=[e]\) by incidence averaging so that
\begin{equation}\label{basecost}
 \E_{\pi\ni E}
     \left(a_\pi+d_\pi(E)+\E_{P\in\pi}d_\pi(P)\right)=O(\eps).
\end{equation}
For a line \(\ell\) through \(E\) in \(\pi\) put
\[
 b(\pi,\ell)=a_\pi+d_\pi(E)+
       \E_{P\in\ell\setminus\{E\}}d_\pi(P).
\]
Its mean on uniform incident flags through \(E\) is \(O(\eps)\).

For two planes sharing \(\ell\), if
\(b=b(\pi,\ell)+b(\sigma,\ell)\) is sufficiently small, there
is a \(k\)-linear isomorphism \(B:V_\pi\to V_\sigma\) aligning
the readings at \(e\) up to a constant with error \(O(b)\).
It also aligns them, with point-dependent constants, at a uniform
other point of \(\ell\) with mean error \(O(b)\).

Indeed choose \(v\) uniformly in the vector line space outside \(ke\).
For \(e,v,e+v\) use the comparison in Section~\ref{align} with
cost \(a_\pi+a_\sigma\) plus the six point losses. At each point
the sum of the two domain losses bounds the probability that
the observed letter lies outside the intersection of the chart
domains. The two reading laws are within the stated order of squared
Hellinger distance of uniform by comparison to the two local maps.
By \eqref{change} their overlapping domains therefore give a partial
bijection of the two spaces covering all but the stated order of
the uniform mass at both ends. The sum test transfers by the same
estimate on pairs. Averaging the sum of the two costs gives a
choice of \(v\) with cost \(O(b)\) for \(e,v,e+v\) and mean
cost \(O(b)\) for \(te,v,te+v\) over \(t\ne0\).

The first comparison gives an additive isomorphism \(B\).
For all but \(O(b)\) of the nonzero \(t\), the second cost is
below the uniqueness threshold, so uniqueness at \(v\) and
homogeneity at \(e\) give \(B(tx)=tB(x)\) for every \(x\).
The scalars satisfying this identity for every \(x\) form an
additive subgroup containing more than half the field, hence
the whole field. For a fresh \(v\) with small comparison cost the
linear part agrees by uniqueness at \(e\). Charging unit loss
on the exceptional fraction \(O(b)\) gives the mean estimate.

Take independent uniform planes through \(E\) and choose in each
a uniform line through \(E\). If the lines differ, compare both
planes to the plane spanned by the lines. Otherwise compare
directly. The outside flags are uniform. Conditional on distinct
lines, each intermediate flag is uniform by the action fixing
\(E\). The expected total cost is \(O(\eps)\). Fix a reference
plane and comparison paths from each plane to it with this mean
cost, by averaging. Outside an \(O(\eps)\) fraction of planes
this gives exact isomorphisms into the reference space \(V\)
aligning the readings at \(e\) up to translations with mean error
\(O(\eps)\). Transport all retained charts by these isomorphisms.

For a random line through \(E\) and two independent uniform planes
containing it, the two transported readings agree at a uniform
other point up to translation with mean error \(O(\eps)\).
Indeed the direct comparison and the two earlier alignments at
\(e\) have that mean cost. Whenever all three costs are small
the direct linear part is the identity by uniqueness at \(e\).
Discarded planes and failed comparisons cost a unit each.

At each point other than \(E\) choose a chart from one plane
containing its line with \(E\). Independent uniform choices give,
in expectation, mean domain and image losses and marginal squared
Hellinger errors \(O(\eps)\) by \eqref{basecost}. They also give
mean disagreement \(O(\eps)\) up to translation with a chart from
a uniform plane through the line by the preceding comparison.
On a discarded plane use an empty chart into \(V\). Choose the
charts so the sum of these means has the same bound. At \(E\)
choose a retained plane of small point loss and alignment error
\(O(\eps)\) by \eqref{basecost} and averaging. Extend the readings
\(f_v\) homogeneously with \(f_0=0\).

\subsection{Removal of the translations by a single outcome}
\begin{proof}[Conclusion of Theorem~\ref{average}]
Choose uniform independent vectors \(v,w\) in \(k^r\) and a
uniform plane containing \(e,v,w\). By invariance the plane is
uniform through \(E\). For each of \(v,w,v+w\), conditional on
this plane and on being outside \(ke\), its projective point
is uniform in the plane away from \(E\), by the stabilizer of
\(e\) and the plane. On \(ke\) we use the comparison at \(E\)
or the exact zero reading. Comparing the selected charts at these
three vectors to the local linear map gives
\[
       \E_{v,w}\min_{z\in V}\Pr\{f_v+f_w-f_{v+w}\ne z\}
                       =O(\eps).
\]
The three comparisons can have different translations. Their sum
with the indicated signs gives a candidate \(z\) for each pair
and plane, which suffices for the minimum.

For two independent outcomes the two additive defects therefore
agree with mean error \(O(\eps)\). Fix one outcome \(\omega_0\)
for which the same bound holds against a fresh outcome. Translate
the charts by setting \(g_v=f_v-f_v(\omega_0)\).
The resulting random function is homogeneous and its mean additive
error is \(O(\eps)\). Average \eqref{decoder} over \(v\).
Restricting to nonzero vectors costs at most an absolute factor.
This proves the first line of \eqref{avgconcl}. Translations
preserve the marginal estimates.

For a uniform noncollinear triple the three chart readings are
within \(O(\eps)\) in mean squared Hellinger distance of the
uniform product by \eqref{avgtests} and the marginal bounds.
The coupling to the evaluations of \(L\) costs \(O(\eps)\) on
average. Evaluating at the triple is a bijection on maps out
of its span, a uniform plane. This proves the second line.
If \(V=0\) each chart has at most one letter, which proves
the concentration assertion.
\end{proof}

\section{Prediction between two systems}\label{predict}

Choose a separate prediction rule at each point. On a line the
three rules must approximately respect addition. Comparing lines
identifies a common linear part, and the remaining constants
give the translation of the whole map.

\begin{theorem}\label{quotient}
Suppose two systems \(X,Y\) on the same projective space satisfy
\eqref{avgtests} with errors \(\eps_X,\eps_Y\). Fix any
reconstructions as in Theorem~\ref{average}, with output spaces
\(V,W\) and maps \(L,M\). Suppose
\[
             \E_P\min_D\Pr\{D(X_P)\ne Y_P\}\le\eta .
\]
For \(\tau=\eps_X+\eps_Y+\eta\) sufficiently small there are
a surjective linear \(B:V\to W\) and a deterministic linear
\(b:k^r\to W\) such that
\[
                    \Pr\{M=B L+b\}\ge1-O(\tau).
\]
They are unique among pairs with success greater than \(9/10\).
Conversely such a rule of error \(\gamma\) gives mean local error
at most \(\gamma+O(\eps_X+\eps_Y)\). In particular two reconstructions
of one system agree up to a linear isomorphism and a deterministic
linear translation except with probability \(O(\eps_X+\eps_Y)\).
\end{theorem}
\begin{proof}
Invert the source chart, predict the target letter and apply the
target chart, with arbitrary defaults. Obtain maps \(P_v:V\to W\)
at the chosen representatives and set \(P_{tv}(x)=tP_v(t^{-1}x)\)
for \(t\ne0\). Then
\[
              \E_{v\ne0}\Pr\{M(v)\ne P_v(L(v))\}=O(\tau).
\]
For a uniform linearly independent ordered pair \(v,w\), the three
vectors \(v,w,v+w\) are marginally uniform nonzero. Thus
\begin{equation}\label{pairtest}
                P_{v+w}(x+y)=P_v(x)+P_w(y)
\end{equation}
holds with mean error \(O(\tau)\) at \(x=L(v),y=L(w)\).
Completing the pair to an independent triple and projecting
\eqref{avgconcl} shows that the input pair law has mean squared
Hellinger distance \(O(\eps_X)\) from uniform on \(V^2\).
Use \eqref{change} to transfer \eqref{pairtest} to uniform
independent \(x,y\).

Assign to each \(v\ne0\) the unique affine map \(B_v x+c_v\)
with additive part \(B_v\) agreeing with \(P_v\) on more than
\(9/10\) of \(V\), or zero if none exists. The assignment respects
scalar conjugation. When the error of \eqref{pairtest} for a pair
is below a small fixed threshold, Lemma~\ref{pexider} gives both
assignments with the same additive part and approximation errors
at most twice the pair error. Charging unit cost to the other
pairs proves mean approximation error \(O(\tau)\) and disagreement
of additive parts on only \(O(\tau)\) of the independent pairs.

For two independent uniform nonzero draws, possibly proportional,
insert a third vector uniform outside their two spans of dimension
one. Both new pairs have the uniform linearly independent pair law
by invariance. Consequently the additive parts have a common mode
\(B\) of mass \(1-O(\tau)\). Scalar conjugation preserves their
distribution, so uniqueness of the mode gives \(k\)-linearity.
Replacing the additive parts by \(B\) in \eqref{pairtest} now gives
\(c_{v+w}=c_v+c_w\) except on \(O(\tau)\) of the independent pairs,
by simultaneous success of the original and three approximation
tests. Set \(c_0=0\). The relation is automatic on dependent pairs
by homogeneity. Lemma~\ref{decode} gives a linear \(b\) agreeing
with \(c_v\) on all but \(O(\tau)\) of the vectors.

Transfer the resulting approximation back to \(L(v)\) using
\eqref{change}. Then
\(\E_{v\ne0}\Pr\{M(v)\ne B L(v)+b(v)\}=O(\tau)\).
Any two distinct maps disagree on at least half the nonzero vectors,
so the whole-map error is \(O(\tau)\).
If \(B\) were not onto, the predicted evaluation would lie in a
coset of a proper subspace at each point. Uniform measure gives
its complement mass at least \(1/2\), contradicting \eqref{change}
and the mean marginal estimate for \(M\).

Two rules with different linear parts agree at any nonzero vector
with probability at most \(1/2\) for a uniform input. Their mean
agreement under \(L(v)\) is at most \(1/2+O(\sqrt{\eps_X})\)
since \(\TV\le h\) by Cauchy--Schwarz. This excludes two whole-map
success probabilities above \(9/10\). For equal linear parts
distinct translations never agree as maps. For the converse apply
the affine rule between the two charts and invert the target chart.
For identical observations apply the result in both directions.
Surjections both ways between finite spaces force equal dimensions.
\end{proof}

A bound \(\E_P H(Y_P\mid X_P)\le\eta\) in nats suffices by modal
prediction. For independent uniform maps \(L_i:k^r\to V_i\) and
a uniform map \(M:k^r\to W\) coupled arbitrarily to them, apply
the theorem to the direct sum of the \(L_i\). Local prediction
from the list of evaluations with mean error \(\eta\) gives
\[
         M=b+\sum_i B_i L_i
         \quad\text{with probability }1-O(\eta),\qquad
                   \sum_i B_i(V_i)=W .
\]
The constant is independent of the number of input maps.

\section{Sharp prediction bounds for linear maps}\label{precision}

Write \(q=|k|\), \(r\ge3\), and set
\[
 N=\frac{q^r-1}{q-1},\qquad t=q^{r-1},\qquad a=\frac{N-1}{2N}.
\]
Thus \(N\) is the number of projective points, and \(t\) the
minimum number of them on which two distinct linear maps can differ,
by counting points outside a hyperplane.

\begin{theorem}\label{sharp}
Let \(L:k^r\to V\) be a random linear map such that
\((L(v),L(w))\) is uniform on \(V^2\) for each linearly independent
pair \(v,w\). Couple \(L\) arbitrarily to a random linear map
\(M:k^r\to W\). Set
\[
 \eta=N^{-1}\sum_P\min_D\Pr\{M(v_P)\ne D(L(v_P))\},\qquad
 p=\min_{B,b}\Pr\{M\ne B L+b\},
\]
with arbitrary local functions and deterministic linear
\(B:V\to W,\ b:k^r\to W\). If \(\eta\le10^{-2}\), then
\begin{equation}\label{gain}
       p\le\tfrac52\eta,\qquad
       N\eta\ge tp-s_a(p),\qquad
       s_a(p)=\frac{1-\sqrt{1-4ap}}{2a}.
\end{equation}
For each fixed \(q,r\), equality in the second inequality occurs
at positive \(p\) tending to zero, even with \(M\) distributed as
\(L\). The first two coefficients in
\[
             N\eta\ge(t-1)p-ap^2-O(p^3)
\]
remain sharp when both maps are individually uniform on their
entire map spaces.
\end{theorem}

\subsection{An initial bound from the local errors}

Two vectors can be compared through any common partner with
small local errors. Over a field the partners of a nonzero vector
are the vectors outside its span. Over a local ring we use pairs
whose reductions are linearly independent.

\begin{lemma}\label{start}
Let \(R\) be a finite unital local ring and \(L,M\) random linear
maps on the free left module \(R^r\) into finite left modules.
Let \(U\subset R^r\) be nonempty and stable under left multiplication
by units, with the unit action free. Suppose each \(v\in U\) has
at least \(6|U|/7\) partners \(w\in U\) for which \(v+w\in U\)
and \(L(v),L(w)\) are independent uniform. Suppose each nonzero
linear map into the target of \(M\) is nonzero on at least half
of \(U\). If the mean local error on \(U\) is \(\eta\le10^{-2}\),
some linear \(B,b\) satisfy
\[
                       \Pr(M\ne BL+b)<0.113 .
\]
This rule is uniquely optimal even among rules with additive \(B\).
\end{lemma}
\begin{proof}
The increment proof of Lemma~\ref{pexider} gives a common additive
part whenever the equation error \(\rho\) is less than \(1/6\),
since \(1-2\rho>4\rho\) and \(6\rho<1\). If \(\lambda\) denotes
the error of either input approximation after choosing its modal
constant, the residual has collision probability at least
\(1-2\rho\) and at most \((1-\lambda)^2+\lambda^2\). Hence
\[
       \lambda\le2\rho,\qquad \lambda(1-\lambda)\le\rho .
\]
It follows that \(\lambda<1/4\), giving uniqueness. When
\(\rho\le1/8\) we have \(\lambda<1/6\) and
\(\lambda\le6\rho/5\).

Choose modal rules \(P_v\) on orbit representatives and put
\(P_{uv}(x)=uP_v(u^{-1}x)\) for units \(u\). Write \(\delta_v\)
for their errors. On a partner pair, \eqref{pairtest} has uniform
error at most \(\delta_v+\delta_w+\delta_{v+w}\).
Call \(v\) good if \(\delta_v\le1/10\). For any two good
\(v,v'\), at least \(5/7\) of \(U\) consists of common partners.
On this set both translations by \(v,v'\) are injections into
\(U\). Hence some common partner satisfies
\[
                 \delta_w+\delta_{v+w}+\delta_{v'+w}
                             \le21\eta/5 .
\]
Both equation errors are at most \(1/10+21\eta/5<1/6\).
Uniqueness at \(w\) identifies the additive parts at \(v,v'\).
Their common value \(B\) commutes with every unit by equivariance
and uniqueness. For a nonunit \(z\), subtract the identities for
\(1+z\) and \(1\). This proves \(R\)-linearity.

For fixed good \(v\), averaging over its partners gives one with
\(\delta_w+\delta_{v+w}\le7\eta/3\), hence \(\rho<1/8\).
The best constant prediction of \(M(v)-BL(v)\) has error at most
\[
                 \delta_v+\tfrac65(\delta_v+7\eta/3)
                    =\tfrac{11}5\delta_v+\tfrac{14}5\eta .
\]
The bad fraction \(\beta\le10\eta\) contributes at least
\(\beta/10\) to the original mean. Thus the sum of the constant
prediction errors on good vectors divided by \(|U|\) is at most
\(5\eta-11\beta/50\). Two distinct realizations of \(M-BL\)
differ on at least \((1/2-\beta)|U|\) good vectors. For independent
copies their probability of being distinct is at most
\[
            \frac{2(5\eta-11\beta/50)}{1/2-\beta}
                              \le20\eta\le1/5 .
\]
A modal map \(b\) therefore has mass \(1-p_0\ge4/5\).
Separating this atom from the others gives
\(2p_0(1-p_0)\le1/5\), whence \(p_0\le(1-\sqrt{3/5})/2<0.113\).
A competing rule with a different additive part agrees with
this rule with probability at most \(1/2\) by evaluating at
one member of \(U\) and using the proper kernel bound. Distinct
translations with the same part never agree as maps.
\end{proof}

\subsection{The gain from changes at individual points}
Apply Lemma~\ref{start} over the field. The partner fraction is
\(1-1/N\ge6/7\) and the minimum disagreement fraction is
\(t/N>1/2\), so \(p<0.113\).
Fix an optimal whole-map predictor with failure event \(\mathcal E\).
At point \(i\) let \(D_i\) be the event that the chosen optimal local
rule differs from this predictor's evaluation. Put
\(s_i=\Pr(D_i)\), \(R=\sum_i\ind_{D_i}\), \(s=\E R\).
The events are pairwise independent, since they depend only on the
individual input readings. Thus
\[
           \E\binom R2=\sum_{i<j}s_i s_j\le as^2,\qquad
           \E R^2\le s+s^2.
\]
On \(D_i\) the conditional probability of \(\mathcal E\) given
the local input is at least \(1/2\), since a different letter is a
mode. Consequently \(s/2\le\E[R\ind_{\mathcal E}]\).
Cauchy--Schwarz gives
\(s\le4p/(1-4p)<1\) by the initial bound.

Before the local changes the expected number of erroneous points
is at least \(tp\). Each change costs one off \(\mathcal E\)
and saves at most one on it. Since
\(R\ind_{\mathcal E}\le\ind_{\mathcal E}+\binom R2\),
the total gain is at most
\begin{equation}\label{gainbound}
        2\E[R\ind_{\mathcal E}]-s
                  \le\min\{s,2p-s+2as^2\}.
\end{equation}
Since \(2a<1\) and \(s<1\), this gives
\[
        N\eta\ge(t-2)p+s-2as^2\ge(t-2)p.
\]
Now \(t\ge(N+1)/2\) and \(N\ge7\), so
\(p\le7\eta/2\le0.035\). Substituting once more gives \(s<1/6\).
On this shorter interval the first function in \eqref{gainbound}
increases and the second decreases. They cross at the small root
\(s_a(p)\) of \(s-as^2=p\), which is at most \(1.025p\) by
the root formula. Hence \(N\eta\ge tp-s_a(p)\). Since
\((t-1.025)/N\ge 1/2-0.525/7>2/5\), this gives \eqref{gain}.
Expanding the root gives the claimed coefficients.

\subsection{Equality with pairwise uniform readings}\label{pairwise}
Fix representatives \(v_1,\ldots,v_N\). We construct local events
of equal probability which are pairwise independent and have no
triple intersections. Let \(K/k\) be an extension of degree
\(d\ge r\) with \(|K|>\binom N3\). The roots
of \(x^{q^d}-x\) in its splitting field form such a field for
large \(d\), by the power identities and the absence of repeated
roots. Choose a linear injection \(u:k^r\to K\). For independent
uniform \(\xi,\zeta\in K\) put
\[
                      Z(v)=u(v)\xi+u(v)^q\zeta .
\]
This is \(k\)-linear. For independent \(v,w\) the two coefficient
rows are independent over \(K\), since \(u(v)/u(w)\) is outside
the fixed field \(k\) of the \(q\)-power map. Choose values
\(z_i\in K\) so that no three equations \(Z(v_i)=z_i\) hold
together. For any triple the first two equations determine
\(\xi,\zeta\), giving failure probability \(1/|K|\) for independent
uniform choices of the three targets. The union bound suffices.

Let \(H:k^r\to k\) be an independent uniform linear functional.
On \(V=W=K\oplus k\) put
\[
       L=(Z,H),\qquad I=\{i:Z(v_i)=z_i\},\qquad
       M=(Z,H+\lambda_I).
\]
Choose \(\lambda_\varnothing=0\). For each possible nonempty
\(I\) choose a linear functional taking value one on its one
or two representatives. Conditional translation preserves the
uniform law of \(H\), so \(M\) has the law of \(L\).

Writing \(\alpha=1/|K|\), the identity predictor fails with
probability \(p_*=N\alpha-\binom N2\alpha^2\).
Any distinct affine rule disagrees with the identity with
probability at least \(1/2\), by testing at a single nonzero
vector where the two affine functions differ and using uniformity
there. Thus for small \(\alpha\) the identity is optimal.
On each failure exactly \(t\) points are erroneous. At point \(i\)
the input reveals whether \(i\in I\). If so, adding one in the
last coordinate is correct. Otherwise, conditional on the full
local input, another event occurs with probability at most
\((N-1)\alpha\) by pairwise uniformity and independence of \(H\).
Leaving the answer unchanged is then optimal. Hence
\[
        N\eta=tp_*-N\alpha,\qquad p_*=N\alpha-a(N\alpha)^2.
\]
This gives equality in \eqref{gain} for arbitrarily large extensions.

\subsection{Uniform maps}
\begin{proof}[Conclusion of Theorem~\ref{sharp}]
Replace \(Z\) by a uniformly random linear map to \(k^d\), \(d\ge N\),
and choose linearly independent targets \(z_i\in k^d\).
Now \(\alpha=q^{-d}\). A collinear triple of events is impossible,
and a noncollinear triple has probability \(\alpha^3\). Use any
nonzero \(\lambda_I\) when at least three events occur. The maps
\(L,M\) are each uniform on the full space. The identity is
again globally optimal for large \(d\). We have
\[
 p=N\alpha-\binom N2\alpha^2+O_N(\alpha^3),\qquad
 N\eta=tp-N\alpha+O_N(\alpha^3).
\]
Indeed the local change by one at every event can lose only on
the exceptional outcomes with at least three events. Off its
own event the unchanged prediction is still optimal, and even an
optimal change at the event can save at most one. Eliminate
\(\alpha\) to obtain the asserted sharp second order.
\end{proof}

\section{The extremal role of the Fano plane}

\begin{theorem}\label{envelope}
Under the assumptions of Theorem~\ref{sharp}, take the supremum
over all finite fields, \(r\ge3\), finite-dimensional output
spaces and joint laws with \(\eta\le e\). For \(0\le e\le10^{-2}\),
\begin{equation}\label{quadratic}
              \sup p=7x-21x^2,\qquad
              x=\frac{3-\sqrt{9-48e}}{24}.
\end{equation}
The same supremum holds when \(M\) must have the law of \(L\).
If \(L\) is uniform on its entire map space, then
\begin{equation}\label{cubic}
        p\le7x-21x^2+21x^3,\qquad
        3x-12x^2+12x^3=e,\qquad 0\le x\le1/200.
\end{equation}
Equality in \eqref{cubic} holds along a sequence of positive
\(e\) tending to zero with both maps uniform on the full map
space. Section~\ref{localrings} determines the exact supremum
at intermediate values as well.
\end{theorem}

\subsection{Optimization over ranks and fields}
Since \(p\le0.025\) and \(a\le1/2\), we have
\(s_a(p)=2p/(1+\sqrt{1-4ap})\le1.025p\).
For \(N\ge8\), use \(t=(N(q-1)+1)/q\) to obtain
\begin{equation}\label{other}
 \eta\ge(1-1/q)p+\frac{p/q-s_a(p)}N
 \ge \left(\frac12-\frac{0.525}{8}\right)p>\frac37p
 \qquad(p>0).
\end{equation}
The lower comparison is smallest at \(q=2\) for fixed \(N\).
Only \(N=7,q=2,r=3,t=4\) remains. There \eqref{gain} gives
\(\eta\ge(4p-s_a(p))/7\), an increasing function of \(p\) on
this range, at most \(3p/7\). With \(s_a(p)=7x\) its value is
\(3x-12x^2\), and \(p=7x-21x^2\). This proves the upper bound
in \eqref{quadratic}, in particular \(p<0.025\).

Use Section~\ref{pairwise} in the binary plane with \(|K|=64>35\).
Adjoin to \(Z\) an independent uniform linear map
\(Z':\F_2^3\to\F_2^d\), leaving this new coordinate unchanged
in the output. Require at \(i\) both \(Z(v_i)=z_i\) and
\(Z'(v_i)\in A\), for the same subset \(A\subseteq\F_2^d\).
The events remain pairwise independent with no triple intersection.
Their common probability \(|A|/(64\cdot2^d)\) can approach any
\(x\) in \eqref{quadratic} from below. The entire local input
at each point is independent of each other single event.
The optimality argument of Section~\ref{pairwise} applies, so
these laws attain the supremum in the limit with \(M\) distributed
as \(L\).

\subsection{The cost of independent triples}
Assume \(L\) is uniform on the full map space. By \eqref{other}
it suffices to improve the bound in the binary plane. Retain the
events \(D_i\) of Section~\ref{precision}. We may assume
\(p\ge7\eta/3\), since the proposed upper bound is at least
\(7e/3\). We have \(s<1/6\), so \eqref{gainbound} gives
\[
        \tfrac56s\le s-\tfrac67s^2\le7\eta-2p\le7\eta/3,
                 \qquad s<0.03 .
\]
We claim
\begin{equation}\label{union}
                \Pr(R>0)\ge s-\tfrac37s^2+\tfrac3{49}s^3 .
\end{equation}

Let \(J\) count the noncollinear triples among points at which
\(D_i\) occurs, and put \(\Delta=\ind_{\{R>0\}}-R+\binom R2\).
For \(1\le R\le4\), \(\Delta=\binom{R-1}{2}\ge3J/4\), with
slack one when exactly a line occurs. Every five points contain
a line, since a set of nonzero binary vectors containing no
line is disjoint from its translate by any member and the ambient
space has size eight. For each line \(\ell\) let \(u_\ell\)
be the probability that all its events occur. Each outside reading
is independent of the entire restriction to its span by full
uniformity. Thus the probability of exactly that line is at least
\((1-s)u_\ell\), and \(\Pr(R\ge5)\le s\sum_\ell u_\ell\).
There are 28 noncollinear triples. The negative slack on \(R\ge5\)
is at most 21 per outcome. Since \(1-s-21s>0\), it follows that
\[
          \E\Delta\ge \tfrac34\E J
           =\tfrac34\sum_{\{i,j,k\}\ {\rm noncollinear}}s_i s_j s_k .
\]
The equality uses independence on each vector basis.

At fixed sum \(s\) minimize
\[
        \sum_i s_i-\sum_{i<j}s_i s_j+
             \tfrac34\sum_{\{i,j,k\}\ {\rm noncollinear}}s_i s_j s_k .
\]
The quadratic Hessian on directions of sum zero is the identity.
The cubic Hessian has zero diagonal and off-diagonal entries at
most \(3s/4\) in absolute value, hence norm at most \(6(3s/4)\).
The sum is strictly convex there. By point transitivity its
minimum is at \(s_i=s/7\), giving \eqref{union}.

Since \(\E[R\ind_{\mathcal E}]\le p+s-\Pr(R>0)\), the gain
in \eqref{gainbound} is now at most
\[
           \min\{s,2p-s+2(3s^2/7-3s^3/49)\}.
\]
Its maximum is at the small solution of
\(p=s-3s^2/7+3s^3/49\). Both the solution and the actual \(s\)
lie in \([0,0.03]\), where the second function decreases.
Putting the solution equal to \(7x\) yields
\(p=7x-21x^2+21x^3\) and \(\eta\ge3x-12x^2+12x^3\).
Both polynomials increase on \([0,1/200]\). The latter lower
bound at fixed \(p\) is at most \(3p/7\), so \eqref{other}
covers every other space. The cubic term in \eqref{union}
strictly reduces the small root for positive \(p\).

\subsection{Equality at a sequence of errors}
\begin{proof}[Conclusion of Theorem~\ref{envelope}]
Let \(Z:\F_2^3\to\F_2^d\) be uniform linear and use the same
nonzero target \(z\) at all seven points. The set of successes
\(Z(v_i)=z\) is empty or an affine fibre avoiding zero, of size
one, two or four. It contains no line. At size four all four
triples are independent and \(\Delta=3=3J/4\). For at most
two points both sides vanish. Every marginal is \(x=2^{-d}\).

Choose a functional \(f\) with \(f(z)=1\) and an independent
uniform last coordinate \(H:\F_2^3\to\F_2\). Put \(L=(Z,H)\).
When the fibre is nonempty take \(M=(Z,H+f\circ Z)\), otherwise
\(M=L\). Both maps are uniform by conditional translation.
Adding one at a local success is always correct. Otherwise,
conditional on that input, the probability of any other success
is at most \(6x\). Thus these are optimal local rules for large
\(d\), and the identity is globally optimal as before.
Equality in the counting argument of \eqref{union} for these
events gives the probability of a nonempty fibre. On that event
the identity errs at four points and the local rules save exactly
the size of the fibre. Hence
\[
           p=7x-21x^2+21x^3,\qquad \eta=3x-12x^2+12x^3 .
\]
\end{proof}

\section{Prediction over finite local rings}\label{localrings}

There is an exact refinement of \eqref{cubic} at every intermediate
error budget. It holds also over finite local rings, including
noncommutative ones. The refinement depends on the maximum number
of additive quadruples in a subset of a finite abelian two-group.

Let \(R\) be a finite unital local ring, with ideal of nonunits
\(\mathfrak m\) and residue field of order \(q\). The residue
division ring is a field by the class equation argument in
Section~\ref{field}. A point is a unimodular row \(v\in R^r\),
meaning one with a unit entry, up to left multiplication by a
unit. Two points are distant if their reductions are distinct
projective points over the residue field. We use left modules,
and \(r\ge3\). Write
\[
 m=|\mathfrak m|^{r-1},\qquad N_0=(q^r-1)/(q-1),\qquad t_0=q^{r-1}.
\]
There are \(N_0\) classes of points under reduction, each of size
\(m\). Indeed, normalize a fixed unit coordinate to one in each
class and lift the other entries independently.

Let \(L:R^r\to V,\ M:R^r\to W\) be jointly random linear maps
to finite left modules. Assume \(L(v_P),L(v_Q)\) are independent
uniform for distant pairs. Use the same errors \(\eta,p\) as in
Theorem~\ref{sharp}, averaging over all \(mN_0\) points and using
\(R\)-linear \(B,b\). A local rule for \(v\) transports to
\(uv\) by sending \(x\) to \(uP_v(u^{-1}x)\), so the error is
independent of representatives. We call the stronger assumption
that \(L\) is uniform on \(\Hom_R(R^r,V)\) full uniformity.

There are two ways to score a single affine rule. The error
\(p\) charges one for any incorrect map. For a rule \(BL+b\)
attaining \(p\), write
\[
 \lambda=\E_P\Pr\{M(v_P)\ne BL(v_P)+b(v_P)\}.
\]
The difference \(\lambda-\eta\) is the mean improvement from
letting each point choose its own predictor. This quantity enters
the test for composition in Section~\ref{sec:relations}.

Define a continuous function \(F\) on \([0,1]\) by \(F(0)=0\) and
\begin{equation}\label{energyrec}
 F(b+u)=b^3+6bu^2+F(u),\qquad b=2^{-j},\quad
                    j\ge1,\quad 0\le u\le b .
\end{equation}
At dyadic endpoints \(F(b)=b^3\), including \(F(1)=1\).
We prove existence and continuity below. Put
\begin{equation}\label{curve}
      P(x)=7x-21x^2+28x^3-7F(x),\qquad E(x)=4P(x)/7-x .
\end{equation}

\begin{theorem}[Exact prediction curves]\label{ringcurve}
For \(0\le e\le10^{-2}\), take the supremum of \(p\) over
the systems above with \(\eta\le e\).
\begin{enumerate}
\item Under distant-pair uniformity the supremum is
\(7x-21x^2\), where \(3x-12x^2=e\) and \(0\le x\le1/200\).
\item Under full uniformity the supremum is
\[
       \boxed{\quad P(x),\qquad E(x)=e,\qquad 0\le x\le1/200.\quad}
\]
The indicated solution is unique. The cubic comparison
\eqref{cubic} is strictly larger at every positive budget
except those parametrized
by \(x=2^{-j}\) in \eqref{curve}.
\end{enumerate}
In each case the same affine rule uniquely minimizes the whole-map
and mean evaluation errors among affine rules. With \(x\) as in
the respective formula,
\begin{equation}\label{evalopt}
            \sup(\lambda-\eta)=x,\qquad
            \sup\lambda=e+x=\tfrac47\sup p .
\end{equation}
The suprema are unchanged if one fixes any finite local ring
with binary residue field, takes \(r=3\), uses free modules and
requires \(M\) to have the law of \(L\). All three suprema
are attained together in a finite system exactly when \(x\) is
dyadic. Attainment of any one forces attainment of all three.
For \(x=k/2^d>0\) in lowest terms, the minimum input size over
all systems attaining equality is
\[
       \min |V| =
       \begin{cases}
         2^d & \text{with unrestricted output law},\\
         2^{d+1} & \text{with \(M\) distributed as \(L\)} .
       \end{cases}
\]
\end{theorem}

\subsection{The initial estimate and the cost of a changed rule}

A list of rows independent after reduction extends to a basis.
Indeed complete the reduced rows, lift and use elementary row
operations with unit pivots to invert the resulting matrix.
In particular a proper left submodule of \(R^r\) has proper
reduction. Applied to the kernel of a nonzero map, this shows
that the map is nonzero on at least \(t_0\) entire classes.
Equality occurs for a nonzero residue linear functional taking
values in a one-dimensional submodule annihilated by \(\mathfrak m\).

Apply Lemma~\ref{start} to the unimodular rows, taking distant
points as partners. Every row has a
fraction \(1-1/N_0\ge6/7\) of partners. A sum of distant rows
is unimodular, and the distance bound just proved verifies the
last hypothesis. The unit action is free, so averaging over rows
and over points gives the same error. Thus \(\lambda\le p<0.113\).
Two different affine rules disagree on at least half the evaluations
in mean. For different linear parts use uniformity at each point,
and for different offsets with the same linear part use the distance
bound. This proves uniqueness for both scores.

Fix a globally optimal predictor and write \(\mathcal E\) for
its failure event. For any choice of one point per class, let
\(D_i\) be the event of a local change from the global rule at
the chosen point of class \(i\). Let \(T\) count the changes,
\(s_i=\Pr(D_i)\) and \(s=\sum_i s_i\). Denote the two mean
evaluation errors on these selected points by \(\lambda'\)
and \(\eta'\). The events are pairwise independent. Keeping
the actual gain \(G=N_0(\lambda'-\eta')\) in the proof of
\eqref{gainbound} gives
\begin{equation}\label{transversal}
 \begin{split}
 s&\le 4p/(1-4p),\qquad N_0\lambda'\ge t_0p,\\
 G&\le 2\E[T\ind_{\mathcal E}]-s
      \le\min\{s,\ 2p+s-2\Pr(T>0)\}.
 \end{split}
\end{equation}
Indeed \(s/2\le\E[T\ind_{\mathcal E}]\) by modal optimality,
\(\E T^2\le s+s^2\), and
\(\E[T\ind_{\mathcal E}]\le p+s-\Pr(T>0)\).
Every failure affects at least \(t_0\) entire classes, contributing
at least \(t_0p\) expected errors on every transversal.

The pair estimate \(\Pr(T>0)\ge s-(N_0-1)s^2/(2N_0)\)
follows by counting pairs of changes. Put \(a_0=(N_0-1)/(2N_0)\).
Since \(p<0.113\), \eqref{transversal} gives \(s<1\), so
\[
       N_0\eta'\ge(t_0-2)p+s-2a_0s^2\ge(t_0-2)p.
\]
Average over one uniform point in each class. Since
\(t_0\ge(N_0+1)/2\) and \(N_0\ge7\), we have
\(p\le7\eta/2\le0.035\). Thus \(s<1/6\) on every transversal.
On this shorter interval \(2p-s+2a_0s^2\) decreases.
The intersection argument of \eqref{gainbound} gives
\[
 G\le s_{a_0}(p)\le1.025p,\qquad
 N_0\eta\ge t_0p-s_{a_0}(p).
\]
As over fields this gives \(p\le5\eta/2\), strictly for
\(\eta>0\), and \eqref{other} applies outside the binary plane.
For \(N_0\ge8\) we also have
\[
       \lambda-\eta\le \frac{1.025p}{N_0}
          \le\frac{1.025\cdot 2.5}{8}\eta<\frac e3
          \qquad(e>0).
\]
Both parameters in the theorem satisfy \(x\ge e/3\).
Thus only \(N_0=7\) can be extremal at a positive budget.
In this case put \(y=s_{3/7}(p)/7\). Then
\[
       p=7y-21y^2,\qquad \lambda-\eta\le y,\qquad
       \eta\ge4p/7-y=3y-12y^2 .
\]
Since \(y\le1.025p/7<1/200\), monotonicity gives all three
upper bounds for distant-pair uniformity.

\subsection{Simultaneous equations in finite two-groups}

In \(\F_2^d\), order vectors by the integers given by their binary
digits and write \(I_m\) for the first \(m\) vectors. Huczynska,
Rakhmonov and Yip \cite[Theorem 1.3]{HRY} prove that initial
intervals maximize the number of additive tuples with prescribed
set sizes and sum in a set of prescribed size. Taking three
summands and a target set gives the four-set inequality in the
elementary abelian case. We use simultaneous compression on
two-point cosets for a system of equations. The observation
that permits a change of group is that a central binary coordinate
enters every word linearly.

\begin{theorem}\label{word}
Let \(G\) be any group of order \(2^d\), and take subsets
\(A_i\subseteq G\) of sizes \(m_i\), \(1\le i\le l\).
Let \(w_1,\ldots,w_h\) be words in \(l\) variables and their
inverses. For any \(g_1,\ldots,g_h\in G\),
\[
 \#\{x\in\textstyle\prod_i A_i : w_j(x)=g_j\ \text{for all }j\}
 \ \le\
 \#\{y\in\textstyle\prod_i I_{m_i} : \overline w_j(y)=0\
                          \text{for all }j\},
\]
where \(\overline w_j\) is the linear form over \(\F_2\) given
by the exponent sums modulo two. For identity targets the same
group and sets on the right attain the maximum for every system.
\end{theorem}
\begin{proof}
In a nontrivial two-group choose a central subgroup \(H\) of
order two. The class equation makes the centre even, and a
suitable power of a nonidentity central element has order two.
Choose representatives of \(G/H\). Replace \(G\) by
\((G/H)\times\F_2\), each set fibre by the initial segment of the
same size in the binary coordinate, and each target by its image
in the quotient with last bit zero.

Fix a quotient tuple solving all projected equations. If a
fibre is empty, both counts vanish. Otherwise each singleton
fixes its bit and each full fibre
leaves a free bit. Since \(H\) is central, moving all the bits
to the ends of the words gives a linear system on the free bits.
Its matrix consists of the corresponding columns of the exponent
sums modulo two. The representatives, targets and fixed bits
affect only the right sides. With \(f\) free bits and matrix
rank \(r\), there are zero or \(2^{f-r}\) solutions. After the
replacement every right side is zero and there are \(2^{f-r}\).
Thus the count increases weakly on each quotient tuple.
Repeat on the remaining quotient factor, keeping the binary
factors already split off. After \(d\) steps the group is
\(\F_2^d\) and every target is zero.

For \(v\ne0\), use the same operation on \(\langle v\rangle\),
taking as complement the hyperplane with zero bit in the leading
position of \(v\). In the original vector space this moves each
singleton in every pair \(\{u,u+v\}\) to the smaller element,
simultaneously for all the sets. Any change decreases the sum of
the binary indices over all sets. At termination each member of
each set forces inclusion of every smaller vector, by taking
their difference as \(v\). Thus every set is an initial interval.
\end{proof}

\subsection{The energy of a binary interval}

For a subset \(A\) of a finite abelian group \(G\) define
\[
 \mathcal E_G(A)=|G|^{-3}\#\{(a,b,c,d)\in A^4:a+b=c+d\}.
\]
\begin{lemma}\label{binaryenergy}
In any finite abelian two-group,
\(\mathcal E_G(A)\le F(|A|/|G|)\). Equality holds for the
initial binary interval of the corresponding size in an elementary
abelian group of the same order. For four sets \(A_i\) of densities
\(x_i\), the number of solutions of
\(\sum_{i=1}^4\pm a_i=0,\ a_i\in A_i\), divided by \(|G|^3\),
is at most \(\tfrac14\sum_i F(x_i)\), for any fixed signs.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{word} to the single equation \(a+b-c-d=0\)
with all four sets equal to \(A\). For the resulting interval
of density \(b+u\), the first part is a
subgroup of density \(b\) and the remaining part a translate
of an initial interval of density \(u\) in that subgroup.
There are zero, two or four entries in the translated part.
The first contribution is \(b^3\), the second \(6bu^2\) since
one subgroup entry is free, and the last is \(F(u)\) in ambient
normalization. Doubling a binary interval and the ambient size
together just adds a free binary factor. This proves
\eqref{energyrec} at all dyadic rationals.
For the mixed estimate group the four signed terms in two pairs
and use Cauchy--Schwarz on the representation counts. The squared
norm for a pair is bounded by the geometric mean of the two
individual energies by counting equal differences and applying
Cauchy--Schwarz again. Divide by the common normalization and
use the arithmetic-geometric mean inequality.
\end{proof}

\begin{lemma}\label{regularenergy}
There is a unique continuous extension \(F\) of these dyadic
values. It satisfies
\[
  0\le F(x)\le x^3,\qquad
  0\le F(v)-F(u)\le\int_u^v4t^2\,dt\quad(0\le u\le v\le1).
\]
On every \([0,s]\subseteq[0,1]\) the function
\(F(x)-6sx^2\) is concave. Equality \(F(x)=x^3\) for \(x>0\)
holds exactly at the powers of two.
\end{lemma}
\begin{proof}
At cutoff \(2^{-k}\) use \(x^3\) on the initial interval up to
the cutoff and extend by \eqref{energyrec} successively to twice
the preceding length. At a doubling endpoint the two definitions
agree since \(b^3+6b^3+b^3=(2b)^3\). The bound by the cube
propagates since
\[
        (b+u)^3-b^3-6bu^2-u^3=3bu(b-u).
\]
On each smooth piece the derivative lies between zero and \(4x^2\)
by induction, since \(12bu+4u^2\le4(b+u)^2\) for \(u\le b\).
The second derivative is at most \(12x\) by the same recursion.
At each new junction the right derivative is zero and the left
derivative nonnegative. Translated old jumps remain downward.
Thus the approximants minus \(6sx^2\) are concave on \([0,s]\).
All approximants agree at dyadic arguments once the cutoff
is sufficiently small. The common Lipschitz bound gives uniform
convergence and proves the assertions. The displayed cube gap
is strictly positive for \(0<u<b\).
\end{proof}

The binary energy estimate also determines an affine incidence
extremum. By Kov\'acs and Nagy \cite[Lemma 5.4]{KovacsNagy},
the number of affine two-flats containing exactly three
points of an \(m\)-element set \(A\) is
\((m^3-E(A))/6\), where here \(E(A)\) is the unnormalized
ordered quadruple count. To see the identity, every ordered triple
in \(A\) whose sum is outside \(A\) has three distinct members
and determines one such two-flat, counted six times.
Combining this with \cite[Theorem 1.3]{HRY} gives the exact minimum in
\(\F_2^d\),
\[
        \frac{m^3-2^{3d}F(m/2^d)}6,
\]
for every \(m\). Lemma~\ref{energyclass} below identifies all
minimizers up to affine equivalence. The prediction problem
uses the mixed four-set bound over arbitrary abelian two-groups.

\subsection{Six lines and seven four-point sets}\label{sixlines}
Assume full uniformity, \(q=2\) and \(r=3\). A set of four
points complementary to a line of the binary plane will be called
a cap. To preserve the additive relations on all seven caps,
lift the three coordinate vectors to a basis \(u,v,w\) of
\(R^3\) and use the seven points represented by
\begin{equation}\label{sevenrows}
               u,\ v,\ w,\ u+v,\ u+w,\ v+w,\ u+v+w .
\end{equation}
For independent uniform lifts of the three coordinate vectors
each indicated sum is uniform among the lifts of its residue.
Every point in a fixed class has the same number of representatives
with that residue, by the free unit action and binary residue
field. Thus averaging these transversals gives both original
mean errors. We bound \(G\) separately on each transversal.
For \(0.03\le s<1/6\) the pair estimate gives
\[
 G\le 2p-s+\tfrac67s^2
    \le 2p-0.03+\tfrac67(0.03)^2<p ,
\]
since \(p<0.025\). We now treat \(s<0.03\).

Six of the seven residue lines lift to actual lines, since one
of their three rows is the sum of the others. The possible exception
is the triple \(u+v,u+w,v+w\). Furthermore, on every cap the
four rows satisfy a signed sum relation with coefficients
\(\pm1\). For the cap containing the three basis rows this follows
from their sum. For the other six it follows from the two identities
\[
 u+(u+v+w)=(u+v)+(u+w),\qquad
 u+(v+w)=v+(u+w)
\]
and permutations of \(u,v,w\). Every noncollinear residue triple
lifts to a basis. Consequently its three evaluations are independent
uniform, and the probability of four changes on a cap is a signed
four-set count as in Lemma~\ref{binaryenergy} in the additive
group of \(V\). This group is a two-group since a composition
series of the finite module has simple factors over the binary
residue field. Equivalently, the radical is nilpotent and the
successive radical quotients are binary spaces.

Put \(a_i=\Pr(D_i)\) on these seven points, \(s=\sum_i a_i\),
and let \(J,C\) count the noncollinear triples and caps entirely
contained in the changed set. We claim
\begin{equation}\label{capestimate}
 \Pr(T>0)\ \ge\ s-\sum_{i<j}a_i a_j
      +\sum_{\{i,j,k\}\ {\rm noncollinear}}a_i a_j a_k
      -\sum_i F(a_i).
\end{equation}
To verify the combinatorial step define
\[
                D=\ind_{\{T>0\}}-T+\binom T2-J+C .
\]
For \(T\le4\) this is zero except for exactly a line, where
it is one. In fact a four-set contains a line or is a cap.
For \(T=5,6,7\) the pairs \((J,C)\) are respectively
\((8,1),(16,3),(28,7)\), giving \(D=-1,-3,-6\).
These counts follow by removing two, one or zero points from
the plane. In particular any five points contain two lines,
so at least one of the six actual lines occurs when \(T\ge5\).

For each of those six lines let \(u_\ell\) be the probability
of all its changes. An outside evaluation is independent of
the entire triple because two of the lifted rows span the third
and together with the outside row are a basis. Thus
\(\Pr(T\ge5)\le s\sum_\ell u_\ell\) and the probability of
exactly line \(\ell\) is at least \((1-s)u_\ell\). It follows that
\(\E D\ge(1-7s)\sum_\ell u_\ell\ge0\), since \(s<0.03\).
Use pair and basis independence for the second and third moments.
For the cap term apply Lemma~\ref{binaryenergy} and use that each
point belongs to four caps. This proves \eqref{capestimate}.

At fixed \(s\) the right side is minimized at \(a_i=s/7\).
Indeed the quadratic part has Hessian equal to the identity
on the tangent space of the simplex. The cubic Hessian has
zero diagonal and off-diagonal entries bounded by \(s\), hence
operator norm at most \(6s\). By Lemma~\ref{regularenergy},
\(6s\sum_i a_i^2-\sum_i F(a_i)\) is convex. Subtracting the
quadratic \(6s\sum_i a_i^2\) from the smooth part still leaves
Hessian at least \(1-18s>0\) on the tangent space. Average over
the transitive symmetry group of the residue plane to prove the
minimum, including at the nonsmooth points. Thus
\begin{equation}\label{unionexact}
                         \Pr(T>0)\ge P(s/7).
\end{equation}

On \(0\le x\le1/200\) the absolutely continuous function \(P\)
has derivative at least \(7-42x+56x^2>7/2\) almost everywhere
by Lemma~\ref{regularenergy}. Hence \(E\) is strictly increasing
and takes every value in the required range. For a fixed
\(p<0.025\), \eqref{transversal} and \eqref{unionexact} bound
the gain by
\[
                       \min\{s,2p+s-2P(s/7)\}.
\]
The second expression decreases on \(0\le s\le0.03\).
Their intersection \(s=7y\) satisfies \(p=P(y)\) and lies there,
since \(P(0.03/7)\ge0.03-3(0.03)^2/7>0.025\).
As \(p\le7y\), the bound \(G\le7y\) holds on every transversal.
Average to obtain
\[
              \lambda-\eta\le y,\qquad
              \eta\ge4p/7-y=E(y).
\]
Thus \(y\le x\), giving all three upper bounds.
Finally \(P(x)\ge7x-21x^2+21x^3\), strictly except at zero and
powers of two. At fixed \(p\) increasing \(P\) decreases the
inverse argument \(x\) and increases the required local error
\(4p/7-x\). This proves the claimed comparison with \eqref{cubic}.

\subsection{Equality and the size of the input}
Suppose one bound is attained at a positive budget. Then
\(q=2,\ r=3\), and on the corresponding curve equality forces
\(y=x\), hence \(p=\sup p\). Since
\(4p/7\le\lambda\le\eta+x\le e+x=4p/7\), all three bounds
are attained and \(\eta=e\). On the transversals
\eqref{sevenrows} the bounds \(G\le7x\) and \(7\lambda'\ge4p\)
are equalities in mean, hence individually.

On each transversal the two bounds on the gain meet only at
\(s=7x\). At that point the gain equals \(s\), and any strict
improvement in the union bound would reduce it. Thus
\[
        \Pr(T>0)=p,\qquad a_i=x\quad(1\le i\le7).
\]
The equal marginals follow from equality in the quadratic pair
estimate in the first case and strict convexity in the second.
Every change must save one error, so the union of changes is
exactly the failure event \(\mathcal E\) up to null sets. On
each failure the difference \(M-BL-b\) is nonzero at exactly
four selected points, by equality in the distance bound.

Every point occurs in some such transversal. A nonzero difference
is nonzero on at least four entire classes. Hence it vanishes
on the other three classes in their entirety. Their reductions
form a line, since otherwise three zero rows would be a basis.
The kernel contains all radical rows, by subtracting lifts of
one point of this line. Thus the difference factors through
\(\F_2^3\) and takes just one nonzero value.

The nonzero value \(w\) is common to all failures up to a null
set. Any two local inputs requiring changes at
distant points occur together with positive probability. Both
corrections there must equal the unique nonzero value of the
difference. For inputs in the same class compare both to a change
in a different class. This proves the assertion for the selected
representatives, which we can fix throughout since the difference
factors through reduction and every unit reduces to one.

At any point the set of inputs requiring a change has size
\(x|V|\). Thus \(x\) is dyadic and \(|V|\ge2^d\), since the
additive group of \(V\) is a two-group. If \(M\) has the law of
\(L\), the map \(B\) must be invertible. Otherwise its affine
image contains at most half the mass of a uniform output at any
point, whereas \(1-p>1/2\). Write \(h=B^{-1}w\). Fix a point
with representative \(v\) and a changed input \(z\). All its
mass \(1/|V|\) goes to the output \(B(z+h)+b(v)\). This exhausts
the uniform mass there. If \(z+h\) were unchanged, conditional
on that input the probability of a change elsewhere on a
transversal through \(v\) would be at most \(6x\). On the
complement the global rule succeeds, giving additional mass at
the same output. Hence the changed set is invariant under
translation by \(h\), a nonzero element of order two. Its size
is even, proving \(|V|\ge2^{d+1}\).

\subsection{Attainment over each ring with binary residue field}

\begin{proof}[Conclusion of Theorem~\ref{ringcurve}]
First work over \(\F_2\). For dyadic \(x\le1/200\) take a
binary space of size \(2^d\) with \(2^dx\) integral. Translate
the initial interval of this size by the leading unit bit to a
set \(A\) in the affine hyperplane \(f=1\), where \(f\) is the
leading bit. Its normalized energy is \(F(x)\).
Take \(Z:\F_2^3\to\F_2^d\) uniform linear and trigger at a
point when its value is in \(A\). All triggers lie in
\(f\circ Z=1\), so no line triggers. Every noncollinear triple
triggers with probability \(x^3\), and every cap with probability
\(F(x)\), since any three rows of it are a basis and the fourth
is their sum. The preceding counting identity is exact, with
no configurations of size five or more. Thus the probability
of at least one trigger is \(P(x)\).

Adjoin an independent uniform linear functional \(H\).
Keep \(Z\) and replace \(H\) by \(H+f\circ Z\) on a nonempty
trigger set, leaving it unchanged otherwise. Both maps are uniform.
The identity is globally optimal since \(P(x)<1/4\) and any
distinct affine rule differs from it with probability at least
\(1/2\). At each trigger add one locally. At any other local
input the probability of a trigger elsewhere is at most \(6x\),
by pairwise independence. These are optimal local rules, so
\(7\eta=4P(x)-7x\). If the output law is unrestricted, take
just \(L=Z\) and let \(M\) be the functional \(f\circ Z\)
when the trigger set is nonempty and zero otherwise. The same
proof uses the zero global predictor and the local indicators
of membership in \(A\). This realizes the minimum cardinality.
For arbitrary \(x\) approximate from below
by dyadic rationals and use continuity and monotonicity of \(E\).

For the pairwise curve with \(x=k/2^d>0\) in lowest terms, take
the construction of \eqref{quadratic} with the six binary
coordinates of \(K\) and \(d-6\) extra coordinates, choosing
\(|A|=k\). This is possible since \(x<1/64\).
Including \(H\) gives input size \(2^{d+1}\) and identical laws.
For unrestricted output omit \(H\) and set \(M=\lambda_I\),
using the zero predictor globally and the trigger indicators
locally. Each nonempty trigger set has size at most two and
the functional takes value one on it, so the same error count
applies with input size \(2^d\).

For a general finite local ring with residue \(\F_2\), choose
\(0\ne\pi\in R\) annihilated on both sides by \(\mathfrak m\).
One can take any nonzero member of the last nonzero radical
power, starting at \(R\). Indeed the powers stabilize by finiteness,
and if a finite left module \(D\) satisfies \(\mathfrak m D=D\)
it must vanish. Otherwise a minimal generating list would express
its last entry in terms of the list with coefficients in the
radical, and moving its own coefficient to the left gives a unit,
contrary to minimality. Thus the stabilized power is zero.
The embedding \(1\mapsto\pi\) of the residue module is left linear.

Lift the binary \(Z\) to a map \(\widetilde Z:R^3\to R^d\)
uniformly over all lifts of its three basis values, and take a
fresh independent uniform last component \(\widetilde H:R^3\to R\).
For a distant pair the two evaluations are uniform and independent.
Indeed, extend the two rows to a basis and observe that this change
bijects the sets of lifts of the respective residue matrices.
When the residue input was uniform on maps, so is the lifted input.
Translate the last component by the binary change composed with
reduction on the domain and \(1\mapsto\pi\) on the range.
Conditional translation preserves the law. Each trigger at a
residue point is visible at every point of its class. At any
local input without its own trigger, each other residue trigger
has conditional probability \(x\), by distant-pair independence.
Every nonzero change affects four entire classes. Thus the global
and local optimum calculations are unchanged, with the local
correction now equal to \(\pi\).

The same lifting applies to the pairwise uniform construction
of Section~\ref{pairwise} with the additional binary coordinates
used to prove \eqref{quadratic}. Its trigger probability is read
from the full residue input at each point, and the conditional
translation of the independent last component again preserves
the law. In both constructions at a dyadic parameter the affine
rule errs on four classes on every failure, so
\(\lambda=4p/7=\eta+x\). Passage to the limit from below gives
\eqref{evalopt} at every budget, including for free modules over
the fixed ring. At zero take \(M=L\).
\end{proof}

\subsection{The form of every extremal set of changes}

For a nonempty set \(A\)
in a binary vector space, its direction space is the span of
\(A-A\). An affine copy of \(I_m\) means its image under an
invertible affine map of the ambient space.

\begin{lemma}\label{energyclass}
Every \(m\)-element set of maximum additive energy in
\(\F_2^d\) is an affine copy of \(I_m\). Two such sets with
the same difference counts at each vector are translates.
\end{lemma}
\begin{proof}
Assume \(m>0\), and let \(Q\) be the smallest power of two at
least \(m\). We first show that the affine span has size \(Q\).
Apply the directional compressions of Theorem~\ref{word} to the
set until it becomes \(I_m\). Each step preserves energy by
maximality. Reverse the steps, starting from the \(Q\)-point
span of \(I_m\).

Suppose the compressed set \(S\) spans an affine space \(U\)
of size \(Q\), with direction space \(H\), and the compression
direction was \(v\). If \(v\in H\), the previous set lies in
\(U\) and must span it since \(m>Q/2\). Otherwise the previous
set has the form
\[
                  \{z+f(z)v:z\in S\},\qquad f:S\to\F_2 .
\]
Projection along \(v\) sends every additive quadruple to one
in \(S\). Equality of energies implies that every quadruple
in \(S\) lifts, so \(f(z+h)-f(z)\) depends only on \(h\) when
both endpoints belong to \(S\). Every \(h\in H\) occurs by
density. For independent \(h,k\), some coset in \(U\) of
\(\langle h,k\rangle\) contains at least three members of \(S\).
Their three differences are \(h,k,h+k\), so telescoping gives
additivity of the increments. Dependent pairs give it directly.
Thus \(f\) extends affinely to \(U\), proving the span assertion.

Inside \(U\) the complement of an energy maximizer is again a
maximizer at its size. Indeed, writing \(r_S(h)=|S\cap(S+h)|\),
\[
             r_{U\setminus S}(h)=Q-2m+r_S(h)\qquad(h\in H).
\]
The energy count is \(\sum_h r_S(h)^2\) and
\(\sum_h r_S(h)=m^2\). Since \(Q-m<m\), induction inside \(U\)
identifies the complement up to affine equivalence. The last
\(Q-m\) binary vectors in a \(Q\)-point space are a translate
of the first \(Q-m\) by the all-ones vector. This proves the
first assertion, extending affine isomorphisms by completing bases.

For the second assertion, the support of \(r_S\) is exactly
\(H\) by density. Translate the two spans to coincide. The
complements have identical difference counts by the display,
so induction gives a translation between them inside \(H\)
and hence between the original sets. Empty sets and full spans
start the inductions.
\end{proof}

\begin{theorem}\label{triggers}
Let \(L:\F_2^3\to V\) be uniform on its map space and suppose
the full-uniformity bound of Theorem~\ref{ringcurve} is attained
at a positive budget. For any choice of optimal local rules,
let \(A_v\subseteq V\) consist of the inputs on which the rule at
\(v\ne0\) differs from the optimal global rule. There are a linear
map \(S:\F_2^3\to V\) and an affine copy \(A\) of \(I_{x|V|}\)
contained in an affine hyperplane avoiding zero such that
\[
                  A_v=S(v)+A\qquad(v\ne0).
\]
Conversely every such family occurs at equality with unrestricted
output law.
\end{theorem}
\begin{proof}
At equality the four-set bound is sharp on each cap, and the
probability of a whole changed line is zero. Indeed all slacks
in \eqref{capestimate} vanish, and the coefficient \(1-7s\)
is positive. Over \(\F_2\) all seven lines may be used there.

For a real character \(\chi\) of \(V\) write
\(c_v(\chi)=\E_z\ind_{A_v}(z)\chi(z)\). Orthogonality expresses
the normalized cap count as
\(\sum_\chi\prod_{v\text{ in cap}}c_v(\chi)\).
Termwise this is bounded by the sum over characters of the
average of the four fourth powers. Each fourth-power sum is
the corresponding energy, at most \(F(x)\). Hence every set
maximizes energy and the four absolute values agree at every
character, with nonnegative product. Any pair belongs to a cap.
Fourier inversion of the squares gives identical difference
counts for all seven sets.

By Lemma~\ref{energyclass} write \(A_v=t_v+A_*\) with \(A_*\)
one affine copy of the interval. Let \(H\) be its translation
stabilizer. For each cap \(C\),
\[
                         \sum_{v\in C}t_v\in H .
\]
Indeed every character with nonzero coefficient on \(A_*\)
takes value one on this sum by the product sign, and Fourier
inversion gives invariance. Modulo \(H\) the shifts therefore
agree with an affine function. To see this, interpolate on
\(e_1,e_2,e_3,e_1+e_2\), an affine basis. The caps
\(\{e_1,e_2,e_3,e_1+e_2+e_3\}\),
\(\{e_2,e_3,e_1+e_2,e_1+e_3\}\) and
\(\{e_1,e_3,e_1+e_2,e_2+e_3\}\)
force the remaining values. Lift the affine function to \(V\)
and absorb its constant in \(A_*\), giving \(S\) and \(A\).

The map \(L-S\) is uniform. Zero probability of a changed line
therefore says \(A\) has no \(a,b,a+b\) in it. Since \(A\)
occupies more than half its affine span, that span cannot contain
zero. Choose a linear functional \(f\) equal to one on the span.
Conversely take \(M=f\circ(L-S)\) if any evaluation of \(L-S\)
lies in \(A\), and zero otherwise. The cap count and the local
and global optimality argument in the preceding construction give
equality with the prescribed sets.
\end{proof}

\section{Recognition over local rings}\label{sec:localrecognition}

On a projective line over a local ring the point \((1,\alpha)\)
is distant from \((0,1)\) for every slope \(\alpha\). From the
reading \(a+\alpha b\) and \(b\) one recovers \(a\), even for a
singular operator \(\alpha\). This one direction of recovery,
together with independence from \(b\), identifies a graph subgroup
in the partition of Lemma~\ref{partition}.

\subsection{Shears and their auxiliary readings}
\begin{lemma}[Recognition of a shear]\label{shear}
Let \(V,U\) be finite abelian groups. Let \(a,c\) take values
in \(V\) and \(b,d\) in \(U\), with each of \((a,b,c),(a,b,d)\)
within squared Hellinger distance \(\eps\) of its independent
uniform law. Suppose \(W,b\) have independence error at most
\(\eps\). In the following table each entry in the right column
predicts the reading on the left with error at most \(\eps\).
\[
\begin{array}{c|l}
 \text{reading}&\text{predictor inputs}\\ \hline
 W &(a,b),\ (T,c),\ (D,d)\\
 a &(W,b)\\
 T &(W,c),\ (a+c,b)\\
 D &(W,d),\ (a,b+d)
\end{array}
\]
For sufficiently small \(\eps\) there is a unique additive
homomorphism \(\alpha:U\to V\) for which partial bijections
into \(V\) give the readings
\[
            W=a+\alpha b,\qquad T=a+c+\alpha b,\qquad
            D=a+\alpha(b+d)
\]
with error \(O(\eps)\). Their domain probabilities and relative
image sizes are \(1-O(\eps)\).
\end{lemma}
\begin{proof}
Write \(F(a,b)\) for the prediction of \(W\). Let \(G(W,c)\)
and \(J(a+c,b)\) predict \(T\), and let \(K(T,c)\) recover \(W\).
By composition on the observed readings and \eqref{change}, on
uniform independent \(a,b,c\) we have
\[
 G(F(a,b),c)=J(a+c,b),\qquad K(J(a+c,b),c)=F(a,b)
\]
with error \(O(\eps)\). For fixed \(t\in V\) use the second
identity at \((a+t,b,c-t)\). Thus
\[
                 F(a+t,b)=K(G(F(a,b),c),c-t)
\]
with the same order of error. Fixing a good \(c\) gives a
translation rule for the first variable. The two predictions of
\(D\) and recovery of \(W\) from \(D,d\) give the rule for the
second by replacing \((b,d)\) by \((b+t,d-t)\) for \(t\in U\).
Compose the rules and apply Lemma~\ref{partition}. We obtain a
subgroup \(H\le V\times U\) and a partial bijection between
the output of \(F\) and the coset \((a,b)+H\).

Recovery of \(a\) from \(W,b\) gives
\(H\cap(V\times\{0\})=0\), by the shift argument of
Section~\ref{subplane}. Write \(U_0\) for the projection of
\(H\) to \(U\). The coset determines \(b+U_0\), so \(W\)
predicts \(b+U_0\) with error \(O(\eps)\) under the observed
law. By independence and \eqref{change} this prediction also
succeeds with error \(O(\eps)\) when \(b\) is fresh and uniform.
Its success then equals \(|U_0|/|U|\), forcing \(U_0=U\).
Consequently \(H=\{(-\alpha b,b):b\in U\}\) for an additive
\(\alpha\). The quotient coordinate is \(a+\alpha b\), uniform
on \(V\) under uniform inputs. This gives both chart bounds.
For uniqueness, a second chart would predict \(a+\alpha' b\)
from \(a+\alpha b\). Under uniform inputs the latter is independent
of \(b\), so a nonzero \(\alpha'-\alpha\) permits success at most
\(1/2\).

For \(T\) put \(s=a+c+\alpha b\). Under independent uniforms the
two predictors, using the inverse chart at \(W\), are functions
of \((s,c)\) and \((s,b)\), where \(s,c,b\) are independent.
Their agreement with error \(O(\eps)\) gives a function of \(s\)
alone with this error by taking conditional modes. The reverse
prediction and the chart at \(W\) recover \(s\) from that function
and \(c\). Fixing a good \(c\) gives injectivity on a fraction
\(1-O(\eps)\) of \(V\). Invert on this set and transfer back by
\eqref{change}. For \(D\) the independent coordinates are
\(s=a+\alpha(b+d),d,b+d\), and the reverse prediction uses \(d\).
\end{proof}

Throughout the incidence applications the sum readings in the
table are supplied by charts. Inverting each chart on its domain
adds its reading error to the corresponding prediction error.

\subsection{An abstract plane with neighbours}

Suppose the points and lines have neighbour equivalences with
an ordinary projective plane as quotient. Write bars for reduction
to this plane and call two elements of the same type distant
when their reductions differ. Incidence descends to the quotient.
Distant points have a unique joining line, every line contains
a distant pair, and distant lines meet in a unique point over
their residue intersection. In particular each line projects onto
its residue line, by intersection with lines of other directions.

Over a finite local ring \(R\) take the points of
Section~\ref{localrings} in rank three. Lines are free spans of
distant pairs, with incidence given by containment. Two lines
with different reductions meet in a unique point. Indeed each
line is the kernel of a right column obtained by completing its
two rows to a basis. For distinct residue lines the two columns
are independent after reduction and complete to an invertible
matrix, whose inverse gives a generator of their common kernel.

\begin{theorem}[The observable quotient]\label{abstractlocal}
Assume the pair test for distant points, prediction with error
at most \(\eps\) from every distant pair to every point on its
line, and independence error at most \(\eps\) on one triple
noncollinear after reduction. For sufficiently small \(\eps\),
either all readings have atoms of mass \(1-O(\eps)\), or there
are a finite local ring \(R\), a faithful nonzero finite left
\(R\)-module \(V\), and a surjection onto the plane over \(R\)
preserving and reflecting neighbours and mapping each line onto
a line. For representatives of the image points there are charts
and one random \(R\)-linear map \(R^3\to V\) with the pointwise
chart and law bounds of Theorem~\ref{plane}.

In the second case two points have the same image precisely when
one predicts the other with error below \(1/4\). For a distant
pair a point maps into its line precisely when the two-input
prediction error is below \(1/4\). These tests determine the
quotient and \(R\) up to isomorphism. If prediction between
distinct neighbours has error at least \(1/4\), the point and
line maps are isomorphisms.
\end{theorem}
\begin{proof}
Take the tested triangle \(A,B,C\). Choose \(D\in AB,J\in BC\)
with interior reductions and construct \(T,F\) as in
Section~\ref{group}. The six line triples used there have
pairwise distant points within each triple. Thus the mass
comparisons on these triples give a common core size and the
frame calculation supplies \(a,b,c\), their three pair sums
and their total sum. The frame law of \(a,b,c\) is within
squared distance \(O(\eps)\) of uniform on \(V^3\).
If the core size is one, every point concentrates. Indeed for
a point \(P\) off the residue line \(\bar B\bar C\) first
predict \(CP\cap AB\) from \(A,B\), then \(P\) from this
intersection and \(C\). The three choices of pivot cover the plane.

\emph{Side operators.}
Use \(F=AC\cap BT\), whose reading is \(a+c\). For \(W\in AB\)
distant from \(B\), the auxiliary points \(WC\cap BF\) and
\(WC\cap AJ\) give the two last rows of the shear table with
\(U=V\) and \(d=c\). Both are distant from \(C\), giving the
reverse predictions. Hence \(W\) reads \(a+\alpha b\).
For \(P\) off \(\bar B\bar C\), let \(CP\cap AB,BP\cap AC\)
have operators \(\alpha,\gamma\). Conversely any two such side
points determine \(P\), since the two projecting lines are
distant. The two predictors of \(P\) have inputs
\((a+\alpha b,c)\) and \((a+\gamma c,b)\). In the independent
coordinates \(s=a+\alpha b+\gamma c,b,c\) these become
\((s,c)\) and \((s,b)\). Recovering the first side point from
\(P,C\) now gives a chart for \(s\) as in Lemma~\ref{shear}.

For each ordered pair of axes \(i,j\) let \(R_{ij}\) be the
operators on the side with pivot \(i\). Each contains \(0,I\).
On a fixed side, equal operators give equal residue points.
Indeed the corresponding chart readings agree with probability
\(1-O(\eps)\). If the points were distant, their independence
test and the uniform marginals of the two shears would put their
joint law within squared distance \(O(\eps)\) of the uniform
product, which gives agreement probability \(1/|V|\le1/2\).
For a point distant from
the pivot the line test also recovers the second input. Its
operator is then invertible, since a nontrivial kernel bounds
the uniform recovery probability by \(1/2\).

\emph{The ring and its residue classes.}
Take \(W\) on \(AB\) with operator \(\alpha\) and \(Y\) on \(BC\)
with operator \(\beta\), in the indicated orders. The lines
\(WC,AY\) have different reductions and meet off \(\bar B\bar C\).
The first projection has operator \(\alpha\). Prediction from
\(A,Y\) forces the other operator to be \(\alpha\beta\), since
given \(a,b+\beta c\) the residual term is
\((\gamma-\alpha\beta)c\) with \(c\) uniform. This proves
\(R_{ij}R_{jk}\subseteq R_{ik}\) for all distinct \(i,j,k\).
Taking one factor \(I\) identifies all six sets by inclusions
in both directions. Denote the common set by \(R\).

These identifications carry the residue partitions with them.
For example, with \(\beta=I\) use \(Y=J\). The transfer from
\(AB\) to \(AC\) projects first from \(C\) onto \(AJ\), then
from \(B\) onto \(AC\). With \(\alpha=I\) project from \(A\)
onto \(CD\), then from \(B\) onto \(AC\). On the residue sides
these are bijections taking pivot to pivot. Thus each transfer
preserves and reflects equality of residues. Explicitly, with
\(1,2,3\) denoting \(A,B,C\), transfers fixing one index give
the cycle
\[
 R_{12}=R_{13}=R_{23}=R_{21}=R_{31}=R_{32}=R_{12}.
\]
The equalities respect the residue partitions at every step.

The join of the points reading \(a+b+\alpha c\) and \(a+\beta c\)
meets \(BC\) away from \(\bar C\). The two inputs leave \(c\)
uniform, so the operator at the intersection is \(\alpha-\beta\).
Its reduction is \(\bar B\) exactly when the two points project
from \(B\) to the same residue point on \(AC\). Thus \(R\) is a
unital subring of \(\End(V)\), and equality of residues is
equivalent to difference in the class \(\mathfrak m\) of zero.
In the product construction, if \(\bar W=\bar A\), the two
residue lines meet at \(\bar A\). If \(\bar Y=\bar B\), they
meet at \(\bar W\), which projects from \(\bar B\) to \(\bar A\)
on \(\bar A\bar C\). Thus multiplication on either side preserves
\(\mathfrak m\), making it a proper two-sided ideal.
Outside it, recovery of the second input makes the operator
invertible on \(V\), and finiteness puts its inverse in \(R\).
This proves locality and faithfulness.

\emph{Incidence and uniqueness.}
Assign \(P\) the row \((1,\alpha,\gamma)\) in the chart with
pivot \(A\), and use the other two pivots cyclically. The
coefficient of \(b\) is a unit exactly when \(P\) is also in
the chart with pivot \(B\), by projection from \(C\).
On this overlap the second chart reads \(b+\lambda a+\mu c\).
Conditional on \(s=a+\alpha b+\gamma c\), this is
\[
           \lambda s+(I-\lambda\alpha)b+(\mu-\lambda\gamma)c .
\]
The two charts predict one another. Under uniform inputs a
nonzero residual operator gives success at most \(1/2\), so
\(\lambda=\alpha^{-1}\) and \(\mu=\alpha^{-1}\gamma\).
This gives precisely left rescaling by a unit. The same calculation
applies on the other overlaps. Each chart covers every pair of
slopes, and within it equality of residue points is equality of
both projected residues. Any two residue points admit a common
chart or have different sets of available pivots. Hence the point
map is onto and preserves and reflects neighbours.

Complete the rows of a distant pair to a basis. For a third row
the coefficient on the last basis vector vanishes exactly on
their span. In that case the first two evaluations give the
third, with chart error \(O(\eps)\). Otherwise faithfulness
gives conditional success at most \(1/2\) under uniform basis
values. Inverting the input charts and using \(\TV\le h\) gives
observed error at least \(1/2-O(\sqrt\eps)\). With one prescribed
row the same argument uses the two remaining coefficients.
A unimodular multiple of that row has unit multiplier.
This proves the two prediction criteria.

The image of a line is contained in the span of the images of
any distant pair on it. To see equality choose a frame vertex
off its residue line, say \(A\). The opposite side \(BC\)
covers its model side by the two side charts. For any point on
the model line project from the image of \(A\) to that side,
lift there, and intersect the join from \(A\) with the original
line. Both intersections are of distant lines, so containment
forces the desired image. Every model line arises by lifting
a distant pair. A line and its image therefore have corresponding
sets of residue points under the residue bijection. This proves
preservation and reflection of line neighbours. The prediction
criteria determine the quotient incidence structure. If point images are distinct,
equality of two line images gives a common distant pair and
hence equality of the lines.

Finally any such frame in a model plane can be normalized by
a basis change and unit rescalings, since both coefficients of
each designated side sum are units. In normalized coordinates
the product and difference intersections above compute the
ring operations on the first side. This recovers the ring up
to isomorphism. The map with basis values \(a,b,c\) has the
asserted law and supplies every reading after the chosen unit
rescalings.
\end{proof}

\subsection{Two averaged tests in arbitrary rank}

Let \(R\) be a finite local ring as in Section~\ref{localrings}
and \(r\ge3\). A free line or plane in \(R^r\) is the span of
two or three rows independent after reduction, respectively.
A uniform row representative of a uniform point is uniform on
the set of unimodular rows, since the unit action is free.

\begin{theorem}[Reconstruction over a local ring]\label{averagelocal}
Suppose the mean prediction error from a uniform ordered distant
pair to a uniform point of its line is at most \(\eps\), and the
mean independence error on a uniform ordered triple independent
after reduction is at most \(\eps\). For sufficiently small
\(\eps\) the conclusions of Theorem~\ref{average} hold with a
finite left \(R\)-module \(V\), an \(R\)-linear map \(L:R^r\to V\)
and a uniform free plane in \eqref{avgconcl}, with absolute
constants.

For \(V\ne0\), declare two distinct points neighbours when their
independence error exceeds \(1/16\). The error of this decision
is \(O(\eps)\) separately on uniform distant pairs and uniform
distinct neighbouring pairs whenever these classes are nonempty.

If the pair and prediction tests hold on every distant pair
and the triple test holds on one independent residue triple
per free plane, the point and plane bounds hold individually.
For \(V\ne0\) the neighbour decision is then exact.
\end{theorem}

\subsection{The action of the given ring}
First work in a free plane. Choose an ordered basis uniformly.
A uniform \(\alpha\in R\) gives a uniform point \((1,\alpha)\)
among the fraction \(q/(q+1)\) of the line distant from the
second basis point. Unit slopes give the fraction
\((q-1)/(q+1)\ge1/3\) distant from both. A fixed unit gives
this last distribution conditional on the two projective
points, by independent unit rescaling. Thus the mean prediction
cost is at most \(3\eps\) in each of these samplings. More
generally for a pair of rows specified in frame coordinates
and independent after reduction, the ordered pair in ambient
coordinates is uniform by basis extension. This holds conditional
on any auxiliary slopes chosen independently of the frame.
Consequently the same estimates apply when the pair itself
depends on the slopes, provided the target coefficient relative
to that pair is uniform in \(R\), uniform among units or a fixed
unit. The mean pair independence cost is at most \(\eps\) by
projection.

Use the six frame triples of Section~\ref{group}, whose predictions
all have unit coefficients. Their pair tests and the basis test
give the abelian group \(V\) and its seven readings at mean cost
\(O(\eps)\). For each ordered choice of axes \(i,j,k\), with
basis rows \(e_i,e_j,e_k\), apply Lemma~\ref{shear} to
\[
 W=e_i+\alpha e_j,\qquad T=W+e_k,\qquad D=W+\alpha e_k.
\]
Indeed \(T=(e_i+e_k)+\alpha e_j\) and
\(D=e_i+\alpha(e_j+e_k)\). The reverse predictions use
\(W=T-e_k=D-\alpha e_k\) and \(e_i=W-\alpha e_j\).
This accounts for every coefficient, including the case
\(\alpha=0\). Denote the resulting side operator by
\(B_{ij}(\alpha)\), using the frame readings at zero and one.
For a unit also test recovery of \(e_j\) from \(W,e_i\), using
\(W-e_i=\alpha e_j\). This forces invertibility whenever the
list cost is small.

For \(P=e_i+\alpha e_j+\gamma e_k\) the two projections give
\(P=W+\gamma e_k=(e_i+\gamma e_k)+\alpha e_j\).
Use also \(W=P-\gamma e_k\). The conditional argument in
Theorem~\ref{abstractlocal} gives its chart with operators
\(B_{ij}(\alpha),B_{ik}(\gamma)\). These lists have mean cost
\(O(\eps)\) whenever each free slope
separately has an allowed distribution. A zero coefficient
selecting an input costs zero. For multiplication we take
\(\alpha\) uniform among units and \(\beta\) independently
uniform in \(R\). Left multiplication by \(\alpha\) permutes
\(R\), so \(\gamma=\alpha\beta\) is uniform as well.

Predict this last point from \(e_i,e_j+\beta e_k\) with coefficient
\(\alpha\). The product calculation gives
\[
          B_{ik}(\alpha\beta)=B_{ij}(\alpha)B_{jk}(\beta).
\]
Using one factor equal to one and the other uniform in \(R\)
or among units identifies the six assignments in mean, by the
same inclusions as in the abstract plane. Use one assignment
\(B\) for all six. For independent uniform \(s,t\) subtract
\((1,0,t)\) from \((1,1,s)\), testing the prediction of
\((0,1,s-t)\). This yields \(B(s)-B(t)=B(s-t)\).

As in Section~\ref{averages} choose each chart and operator
once, charge unit loss above a fixed small threshold, and use
empty charts and zero operators on failures. A failed frame
has unit loss, and a one-letter core gives the zero module.
Every list has bounded length. Fix a frame with sum \(O(\eps)\)
of the frame error, the mean chart losses and reading errors
in each affine chart, the disagreement fractions of the six
assignments on all slopes and on units, the fraction of singular
unit operators, and the failure fractions in subtraction and in
multiplication with a unit first factor. Here an operator identity
costs one when it fails. Indeed for any list of sufficiently small
cost the conditional prediction argument forces exact equality
of the operators, so each failure indicator is bounded by an
absolute multiple of its list cost.

By Lemma~\ref{decode} for additive groups, \(B\) agrees off
a fraction \(O(\eps)\) of \(R\) with an additive map
\(D:R\to\End(V)\). This also holds on units, which have density
at least \(1/2\). The defect \(D(st)-D(s)D(t)\) is biadditive
and vanishes except on \(O(\eps)\) of pairs with \(s\) a unit.
A proper additive subgroup misses at least a quarter of the
units. For \(q\ge3\) compare its density with \(1-1/q\).
For \(q=2\) the units form the coset \(1+\mathfrak m\), so a
subgroup meeting more than half of them contains this coset
and its differences, hence all of \(R\). Apply this observation
to the subgroup of \(s\) for which the defect vanishes identically
in \(t\). Outside that subgroup at least half the \(t\)'s fail.
Thus \(D\) is multiplicative, and some \(D(s)\) is invertible,
forcing \(D(1)=I\).

Replacing the operators by \(D\) costs \(O(\eps)\) on each
affine chart with two uniform slopes. Choose one chart per
point, bounding the total loss by the sum over the three
charts. The map on the frame values gives the plane conclusion.
In the pointwise case start from the tested basis and apply
each list to the prescribed slopes. The product and difference
identities hold at every pair, giving the action directly.
In this construction the given ring acts through its image in
\(\End(V)\).

\subsection{Comparison through a point}
Apply the plane calculation with the local errors of each plane,
using the zero module and empty charts at unit cost above the
threshold. A uniform plane followed by a uniform distant pair
or independent residue triple gives the ambient distribution by
basis extension. The line of a distant pair is the same in
every containing plane. Write \(a_\pi\) for the squared Hellinger
error of the local map law and \(d_\pi(P)\) for the sum of the
three point losses in \eqref{avgconcl}. Then
\(\E_{\pi,P\in\pi}(a_\pi+d_\pi(P))=O(\eps)\).

For a flag \(P=[e]\in\ell\subset\pi\) use the cost
\[
 b(\pi,\ell,P)=a_\pi+d_\pi(P)+
       \E_{Q\in\ell\ {\rm distant\ from}\ P}d_\pi(Q).
\]
Its mean is \(O(\eps)\) by flag transitivity. For two planes
sharing this flag let \(b\) be the sum of their costs. When
\(b\) is small, compare at \(e,v,e+v\) with \(v\) uniform on
rows of \(\ell\) distant from \(e\). Translation by \(te\)
permutes these rows for every \(t\). Thus some \(v\) gives
comparison cost \(O(b)\) both for this triple and on average
for \(te,v,te+v\) over units \(t\). As in Section~\ref{averages},
the cost is the sum of the two law errors and the six point
losses. The two rows form a basis of the line, so the two
local evaluations are close to independent uniforms in each
plane. Lemma~\ref{pexider} gives an additive isomorphism at
\(P\) up to translation with error \(O(b)\). Uniqueness at
\(v\) gives commutation with all but \(O(b)\) of the units.
The additive subgroup argument above proves \(R\)-linearity.
At \(P\) the linear part is unique by separation on a uniform
input and \eqref{change}.

For two independent uniform planes through a uniform \(P\)
choose a uniform point distant from \(P\) in each. For this
fixed plane pair condition the choices on distinct residue
directions modulo \(\bar P\). Each plane supplies \(q+1\)
equally likely directions, so the conditioning event has
probability at least \(1-1/(q+1)\). The two points and \(P\)
span a free plane sharing a line with each original plane.
All four comparison flags are uniform by invariance under
basis changes. The two comparisons thus cost \(O(\eps)\) in
mean.

Choose a reference plane through each point \(P\) and write
\(V_P\) for its module. Compare it to every incident plane
by the preceding construction. By averaging fix choices with
mean reference point and law errors and mean comparison cost
\(O(\eps)\). Keep the isomorphism
\(J_{P,\pi}:V_P\to V_\pi\) and its translation when the cost
is below a fixed small threshold, charging unit loss otherwise.
Choose the threshold so that the linear parts of any two such
comparisons between the same readings agree, also for compositions
of at most three comparisons. This follows from the uniform
\(1/2\) separation and the sum of the comparison errors.

\subsection{Consistent changes of module}
Fix a representative \(v_P\) for each point. For a distant
edge \(P,Q\) in \(\pi\) use the transport
\[
             T_{PQ}=J_{Q,\pi}^{-1}J_{P,\pi}:V_P\longrightarrow V_Q
\]
when both comparisons are present and
\[
       a_\pi+d_\pi(P)+d_\pi(Q)+d_\pi([v_P+v_Q])
\]
is small. Independent uniform choices of representatives make
the sum point uniform in a uniform incident plane by basis
invariance. Fix representatives so the mean fraction of discarded
edge incidences is \(O(\eps)\). The linear parts of the point
comparisons are unchanged by unit rescaling.

Two retained planes for an edge give the same transport. Indeed
compare their charts on the displayed three points. By
Lemma~\ref{pexider} the changes at \(P,Q\) have a common
additive part. By uniqueness this part equals both
\(J_{P,\sigma}J_{P,\pi}^{-1}\) and
\(J_{Q,\sigma}J_{Q,\pi}^{-1}\). Thus we have one transport
per retained edge, inverted on reversal. On a uniform triple
independent after reduction the transports compose consistently
except with probability \(O(\eps)\), since the spanned plane
witnesses all three edges with that accuracy.

Choose a uniform base \(P_0\) and for each \(P\) a path
\(P_0,Z_P,P\) through a uniform point distant from both.
For a uniform distant edge \(P,Q\) the two paths and the
edge form a closed walk of length five. Join every vertex to
one uniform point distant from them all, possible since there
are at least seven residue points. Subdivide each resulting
residue-collinear triangle by a uniform point off its residue
line. Each of the at most fifteen final triangles is independent
after reduction. The pattern of subdivisions is invariant under
changes of basis, so conditional on this pattern each final
triangle is uniform among independent residue triples. Thus
except with probability \(O(\eps)\) their edges are present
and their transports compose consistently.

For a triangle \(X,Y,Z\) subdivided at \(H\), the three identities
\(T_{XY}=T_{HY}T_{XH}\) and its cyclic variants give
\(T_{YZ}T_{XY}=T_{XZ}\) by cancelling \(T_{YH}T_{HY}\).
The same cancellation around the five boundary edges gives
\[
       T_{PQ}K_P=K_Q,\qquad K_P=T_{Z_P P}T_{P_0 Z_P}.
\]
Fix a base and paths attaining mean error \(O(\eps)\), including
the fraction of points with a missing path. Transport the reference
charts back to \(V=V_{P_0}\), using empty charts on missing paths.
Extend their readings by \(f_{tv}=tf_v\) for units \(t\).
For a uniform distant pair of rows \(v,w\), choose a uniform plane
over their line. Each edge of the triple \(v,w,v+w\) with this
plane is a uniform edge incidence. Thus except at mean cost
\(O(\eps)\) the three points have a common map from the base
module to \(V_\pi\), since \(J_{P,\pi}K_P=J_{Q,\pi}K_Q\)
on each edge. Inverting it on the local linear map gives the
three readings up to three deterministic translations.
Consequently
\begin{equation}\label{ringdefect}
 \E_{v,w\ {\rm distant}}\min_{z\in V}
       \Pr\{f_{v+w}-f_v-f_w\ne z\}=O(\eps).
\end{equation}
In the pointwise case all flag costs are uniformly \(O(\eps)\).
Every edge and path is present, all triangle identities hold,
and the bound inside the average holds for every distant pair.

\subsection{Decoding from unimodular rows}
Let \(g\) be a unit-equivariant function from the unimodular
rows to \(V\). Write \(\rho\) for its failure fraction in
\(g(a+b)=g(a)+g(b)\) on uniform distant pairs. For any
\(v\in R^r\) set
\[
 U_v=\{a:a,a+v\text{ are unimodular}\},\qquad
 D_v(a)=g(a+v)-g(a).
\]
The density of \(U_v\) is at least \(1-2/q^r\ge3/4\).
Take independent uniform \(a,b\) in \(U_v\). Choose \(t\)
uniform subject to the four pairs
\[
 (a,t-a),\quad(a+v,t-a),\quad(b,t-b),\quad(b+v,t-b)
\]
being distant. For \(a\) the forbidden residues of \(t\) are
the line spanned by \(\bar a\) and the translate by \(\bar a\)
of the line spanned by \(\overline{a+v}\). These meet at
\(\bar a\). Each union contains both \(0\) and \(-\bar v\).
For \(\bar v\ne0\) at most \(2(2q-1)-2=4q-4\) residues are
therefore forbidden. For \(\bar v=0\) each union is one line,
so at most \(2q-1\le4q-4\) are forbidden. This leaves at least
half the residues even for \(q=2,r=3\). The joint density relative
to three independent uniform rows is at most \(2(4/3)^2\).
Under that reference law each displayed pair is uniform on
all row pairs, so a failed distant test has probability at most
\(\rho\). Four successes give \(D_v(a)=D_v(t)=D_v(b)\).
It follows that for small \(\rho\) the mode \(L_g(v)\) has
mass \(1-O(\rho)\), uniformly in \(v\).

For each \(v,w\) the bases \(a\) with \(a,a+v,a+v+w\)
unimodular have density at least \(1-3/q^r\). Some such base
realizes all three modes in
\(D_{v+w}(a)=D_v(a)+D_w(a+v)\). Hence \(L_g\) is additive.
Changing the base by a unit gives unit equivariance, hence
\(R\)-linearity by subtraction of the actions of \(1+z\) and
\(1\) for \(z\in\mathfrak m\). For unimodular \(v\), distant
partners have ambient density \(1-q^{1-r}\ge3/4\). More than
half their increments equal the mode. Thus
\begin{equation}\label{ringdecode}
 \ind_{\{L_g(v)\ne g(v)\}}\le
   2\Pr_{a\ {\rm distant\ from}\ v}\{g(a+v)\ne g(a)+g(v)\}.
\end{equation}

\begin{proof}[Conclusion of Theorem~\ref{averagelocal}]
For independent outcomes \(\omega,\omega'\) decode
\(g(v)=f_v(\omega)-f_v(\omega')\), taking the zero map above
the fixed error threshold. By \eqref{ringdefect} the expected
\(\rho\) is \(O(\eps)\). Markov's inequality and
\eqref{ringdecode} give maps \(L_{\omega,\omega'}\) with
\[
 \Pr\{L_{\omega,\omega'}(v)\ne f_v(\omega)-f_v(\omega')\}
                         =O(\eps)
\]
in mean over points, or at each point under the pointwise
hypotheses. For three independent outcomes the maps
\[
        L_{\omega,\omega'}+L_{\omega',\omega''},
          \qquad L_{\omega,\omega''}
\]
disagree on a mean fraction \(O(\eps)\) of the points.
Distinct maps disagree on more than half the points by
Section~\ref{localrings}. Fix one \(\omega''\) for which the
probability of inequality of the two entire maps is \(O(\eps)\),
and put \(L_\omega=L_{\omega,\omega''}\). Now two independent
copies of \(f_v(\omega)-L_\omega(v)\) agree with error
\(O(\eps)\) in mean, or at each point respectively, by the
displayed estimates. Subtract the mode of this residual at each
representative and extend by units. These translations give
the required charts on the original probability space.

The reference charts retain their marginal Hellinger bounds
under isomorphisms and translations. At a uniform independent
residue triple the product inequality and triple test therefore
give mean squared distance \(O(\eps)\) from independent uniforms.
Couple to the three evaluations of \(L\), which determine its
restriction to their free plane bijectively. This proves the
plane-law estimate. In the pointwise case use the tested triple
in each plane. For \(V=0\) the domain bound gives concentration.

For \(V\ne0\) the quotient \(V/\mathfrak m V\) is nonzero by
the minimal generating set argument in Section~\ref{localrings}.
At neighbouring points the two map evaluations are proportional
in this quotient with a fixed nonzero residue multiplier. The
event has probability one for the map and at most \(1/2\) for
independent uniform readings. Outside an \(O(\eps)\) fraction
of neighbouring pairs, both point costs and both marginal squared
distances are below a fixed small threshold, by uniformity of
each point marginal. Coupling and \(\TV\le h\) then give a gap
greater than \(1/4\) between the joint and product probabilities
of this event on the chart readings. Contraction gives original
independence error greater than \(1/16\). For distant pairs use
projection of the triple test and Markov's inequality. Under the
pointwise hypotheses these estimates hold for every pair.
\end{proof}

\subsection{Prediction from nearly uniform pairs}
The restriction law in Theorem~\ref{averagelocal} supplies
the input distribution needed to compare two reconstructions.

\begin{cor}\label{ringquotient}
Let \(L:R^r\to V\) and \(M:R^r\to W\) be jointly random
linear maps over a finite local ring, with \(r\ge3\) and
\(V,W\) finite left modules. Put
\[
 \delta=\E_{P,Q\ {\rm distant}}
 h^2\big(\Law(L(v_P),L(v_Q)),U_{V^2}\big),
 \qquad
 \eta=\E_P\min_D\Pr\{M(v_P)\ne D(L(v_P))\}.
\]
If \(\delta+\eta\) is sufficiently small, a unique pair of
linear maps \(B:V\to W,\ b:R^r\to W\) satisfies
\[
                 \Pr\{M\ne BL+b\}=O(\delta+\eta).
\]
In particular Theorem~\ref{quotient} holds over \(R\) for the
reconstructions of Theorem~\ref{averagelocal}, including
surjectivity and uniqueness up to isomorphism.
\end{cor}
\begin{proof}
Put \(\tau=\delta+\eta\). Extend optimal predictors to
unimodular rows by unit conjugation. For a uniform distant
pair \(v,w\), each of \(v,w,v+w\) is uniform among unimodular
rows. Thus \eqref{pairtest} has mean error \(O(\tau)\) under
independent uniform inputs by \eqref{change}. As in
Theorem~\ref{quotient}, assign the unique additive affine
approximation with agreement above \(9/10\), using zero when
absent. Lemma~\ref{pexider} gives mean approximation error
\(O(\tau)\) and equal additive parts on all but \(O(\tau)\)
of distant pairs.

Between two independent uniform unimodular rows insert a
uniform row distant from both. The two resulting pairs are
uniform distant pairs by invariance. Hence the additive parts
have a common mode \(B\) of mass \(1-O(\tau)\). Unit conjugation
fixes \(B\), so \(B\) is \(R\)-linear. Replacing the additive
parts by \(B\) costs \(O(\tau)\) in mean. The constants are
unit-equivariant and fail addition on a fraction \(O(\tau)\)
of distant pairs, by simultaneous agreement in \eqref{pairtest}.
By \eqref{ringdecode} a linear \(b\) agrees with them on a
fraction \(1-O(\tau)\) of the unimodular rows. Transfer back
to \(L(v)\) by \eqref{change} and use the minimum disagreement
fraction of at least \(1/2\) for distinct maps.

Different linear parts give mean agreement at most
\(1/2+O(\sqrt\delta)\) by projection and \(\TV\le h\).
Different offsets with the same linear part give disjoint
whole-map successes. This gives uniqueness above \(9/10\)
success. For reconstructed systems a uniform free plane over a
uniform distant pair has uniform plane marginal. Projecting
\eqref{avgconcl} thus gives \(\delta=O(\eps_X)\), and chart
inversion adds \(O(\eps_X+\eps_Y)\) to the observed local error.
The target marginal bound rules out a proper image as in
Theorem~\ref{quotient}. Inverting the target chart proves the
converse, and surjections both ways between finite modules are
isomorphisms.
\end{proof}

\section{The entropy cost of false relations}\label{sec:relations}

Consider three linear maps trained separately. In a composition
test the same intermediate reading must be predictable from two
pairs of inputs. Under the uniform law the two predictions use
independent information once a common sum is fixed. Agreement
therefore limits how much the intermediate reading can reveal
about an error in the proposed composition. We first count
simultaneous successes at one point.

\subsection{Agreement and prediction}
For \(0\le a,b\le1\) write
\[
 \mathcal D(a\Vert b)=
 \begin{cases}
 a\log(a/b)+(1-a)\log((1-a)/(1-b)) & a>b,\\
 0 & a\le b ,
 \end{cases}
\]
with the usual limiting values. For fixed \(b\) this function
is convex and nondecreasing in \(a\). For \(0<g\le1\) put
\[
 c=g^{1/l},\qquad m=\lfloor 1/c\rfloor,\qquad
             \Psi_l(g)=mg+(1-mc)^l .
\]

\begin{lemma}\label{multiview}
Let \(Q\) be a law on finite variables \((S,U_1,\ldots,U_l,B,D)\)
with the \(U_i\) conditionally independent given \(S\), \(l\ge2\).
Put \(g_s=\E_Q[\max_z Q(D=z\mid S,B)\mid S=s]\) and
\(g=\E_Q g_S\). For encoders \(f_i(S,U_i)\) with a common
alphabet and decoder \(h\) let \(E\) be the event that the
encoder values coincide and \(h(S,f_1(S,U_1),B)=D\). Then
\[
 Q(E)\le \E_Q\Psi_l(g_S)\le g^{1-1/l}.
\]
If under another law \(P\) a mediator agrees with every encoder
and decodes correctly with simultaneous probability at least
\(a\), then
\[
 D_{\rm KL}(P\Vert Q)\ge
 \mathcal D(a\Vert \E_Q\Psi_l(g_S))
 \ge \mathcal D(a\Vert g^{1-1/l}).
\]
Here \(P,Q\) refer to the displayed variables, and the mediator
may have any coupling to them under \(P\).
\end{lemma}
\begin{proof}
Given \(S=s\), let \(p_{ij}\) be the probability that encoder
\(i\) outputs \(j\). Success with common value \(j\) has mass
at most \(\prod_i p_{ij}\) by independence, and at most \(g_s\)
by using the fixed decoder \(h(s,j,B)\). Put
\(t_j=\min\{g_s^{1/l},(\prod_i p_{ij})^{1/l}\}\).
H\"older gives \(\sum_j t_j\le1\). Pad with extra entries
of size at most \(c=g_s^{1/l}\) to reach total one.
Under this cap convexity maximizes \(\sum_j t_j^l\)
by filling \(\lfloor1/c\rfloor\) entries to \(c\) and placing
the remainder in one entry. Indeed transferring mass from the
smaller of two interior entries to the larger increases the sum
until one hits an endpoint. This proves the first bound.
Since \(t_j^l\le c^{l-1}t_j\), averaging and concavity give
the second. Simultaneous success implies \(E\), so projecting
both laws to its indicator proves the entropy bounds.
\end{proof}

For constant \(g_s=g\) the bound \(\Psi_l(g)\) is attained.
Take \(S,B\) constant and the \(U_i\) independent with the
same masses \(c,\ldots,c,1-mc\), omitting a zero remainder.
Each encoder returns its input. On agreement let \(D\) be
the common value. On disagreement distribute the remaining
mass over fresh symbols with each unconditional mass at most
\(g\). Then the largest mass of \(D\) is \(c^l=g\), and
returning the common value succeeds on the entire agreement event.

\subsection{Learning a shear}
For a finite local ring \(R\) fix \(r\ge3\) and write
\(\mathcal L(V)=\Hom_R(R^r,V)\) for a finite left module \(V\).
Adding a uniform \(A\) to \(BX\) lets us study a linear map
\(B:V\to W\) with arbitrary image. For example, with \(A,X\)
independent uniform maps, \(A+BX\) is uniform even for \(B=0\).

Take jointly random \(A,Y\in\mathcal L(W)\) and
\(X\in\mathcal L(V)\). Suppose \(A\oplus X\) has uniform
evaluations at distant pairs and the mean local error of predicting
\(Y\) from \((A,X)\) is at most \(e\le10^{-2}\). Write \(U(e)\)
for the corresponding whole-map bound in Theorem~\ref{ringcurve}
and \(x(e)\) for its parameter, using the second curve when
\(A\oplus X\) is uniform on the full map space. The theorem
gives a single affine rule satisfying both
\[
 \begin{aligned}
   \Pr\{Y\ne CA+BX+b\}&\le U(e),\\
   \E_P\Pr\{Y(v_P)\ne CA(v_P)+BX(v_P)+b(v_P)\}
      &\le e+x(e).
 \end{aligned}
\]
Here \(C:W\to W\), \(B:V\to W\) and \(b:R^r\to W\) are
linear and unique by the separation in Lemma~\ref{start}.

Take a second occurrence \((A',X,Y')\) with the same law such
that \(A'-A\) is uniform at each point. Let \(h\) be the mean
error of \(Y'-Y=A'-A\) at individual points. If \(C\ne I\),
the nonzero map \(C-I\) acts nontrivially on at least half the
uniform inputs. Thus \(h+2(e+x(e))<1/2\) forces \(C=I\).
We subtract the deterministic offset at each occurrence, composing
the local predictors with the corresponding translations.

The whole-map estimate transfers to a new occurrence at the cost
of the total variation distance between the two joint laws of
inputs and output. For the mean estimate it suffices to add
the mean distance between their joint evaluation laws at each
point. If the training input law itself is at distance \(t\)
from full uniformity, couple it to a uniform pair while retaining
\(Y\). The local error rises by at most \(t\). Apply the second
curve at \(e+t\le10^{-2}\) and add \(t\) to each bound on
returning to the original law.

For independent reconstructions \(A,X\) from
Theorem~\ref{averagelocal}, projection of the two plane laws
and the product bound give mean distant-pair error
\(O(\eps_A+\eps_X)\) for \(A\oplus X\). Corollary~\ref{ringquotient}
then gives whole-map error \(O(e+\eps_A+\eps_X)\) in every
rank. The same difference test identifies the first coefficient
when the difference is uniform at each point and the sum of
its test error and the two whole-map errors is below \(1/2\).

\subsection{Two trials with the same side information}
For the two relations below, a shared translation keeps the
side information fixed and changes the correct answer. The
following count bounds the probability that the encoders agree
and the decoder succeeds.

\begin{lemma}\label{twotrials}
Let \(X,Y\) be independent uniform elements of finite abelian
groups, and let \(T,\Delta\) be homomorphisms on the group of
\(Y\), with \(T\) taking values in the group of \(X\).
If \(\Delta\ne0\), then for arbitrary functions \(f,g,h\),
\[
 \Pr\{f(X)=g(Y),\ h(f(X),X-TY)=\Delta Y\}\le\tfrac12 .
\]
\end{lemma}
\begin{proof}
Choose \(t\) with \(\Delta t\ne0\). Let \(E,E'\) be the
success events at \((X,Y)\) and \((X+Tt,Y+t)\). They have
equal probabilities. Condition on \(X\), and put \(i=f(X)\),
\(j=f(X+Tt)\). If \(i=j\), joint success is impossible because
the decoder inputs agree and the answers differ. If \(i\ne j\),
write \(F=\{g(Y)=i\}\) and \(F'=\{g(Y+t)=j\}\).
Since \(g(Y)\) and \(g(Y+t)\) have the same law and \(i\ne j\),
\(\Pr(F)+\Pr(F')\le1\) conditionally. Hence
\[
 \Pr(E\cap E'\mid X)\le \Pr(F\cap F'\mid X)
 \le \Pr(F^c\cap F'^c\mid X)\le\Pr(E^c\cap E'^c\mid X).
\]
In both cases double failure is at least as likely as double
success. Averaging gives \(2\Pr(E)\le1\).
\end{proof}

\subsection{Composition and subtraction}
Write \(\theta(1)=1\) and for \(d>1\) put
\[
             \theta(d)=\min\{\tfrac12,\Psi_2(1/d)\}.
\]
\begin{theorem}\label{relationentropy}
Let \(\alpha:V_1\to V_2,\ \beta:V_2\to V_3,\ \gamma:V_1\to V_3\)
be \(R\)-linear. On one probability space take random
\(R\)-linear maps \(A,B,C\) from \(R^r\) into \(V_3,V_2,V_1\),
respectively, and random linear maps \(Y,W,Z\) of the types below.
Suppose the three equalities
\[
       Y=B+\alpha C,\qquad W=A+\beta B,\qquad Z=A+\gamma C
\]
have respective mean evaluation errors at most \(u_1,u_2,u_3\).
Whole-map failure bounds also serve as bounds on these means.
At each point predict one mediator from
\((A,Y)\) and from \((W,C)\), then predict \(Z\) from the
mediator and \(B\), using the evaluations at that point.
Let \(\rho\) be the mean sum of these three prediction errors.
Put
\[
 \begin{aligned}
 a&=(1-\rho-u_1-u_2-u_3)_+,&
 D&=r\log(|V_1||V_2||V_3|)-H(A,B,C),\\
 \Delta&=\gamma-\beta\alpha,& d&=|\im\Delta|.
 \end{aligned}
\]
Then with \(b_*=\min\{\theta(d),\,1/|\Delta(\ker\alpha)|\}\),
\begin{equation}\label{eq:rankamp}
       D\ge r\mathcal D(a\Vert b_*)\ge
             r\mathcal D(a\Vert d^{-1/2}).
\end{equation}
At zero errors every nonzero defect satisfies
\[
                D\ge r\max\{\log2,\tfrac12\log d\}.
\]
Each term is sharp even when any two of \(A,B,C\) are independent
uniform maps.

For subtraction take \(\alpha,\beta,\gamma:V\to W\), with
\(A,C\) valued in \(W\) and \(B\) in \(V\). Use the three
equalities
\[
 W_\beta=A+\beta B,\qquad T_\alpha=A+C+\alpha B,\qquad
 T_\gamma=A+C+\gamma B .
\]
The mediator inputs are \((B,C)\) and \((T_\alpha,W_\beta)\).
Predict \(T_\gamma\) using the mediator and \(A\). With the
same error conventions, \eqref{eq:rankamp} holds with
\[
 \begin{aligned}
 \Delta&=\gamma-\alpha+\beta,\qquad d=|\im\Delta|,\\
 b_*&=\min\{\theta(d),1/|\Delta(\ker\beta)|\},\\
 D&=r\log(|V||W|^2)-H(A,B,C).
 \end{aligned}
\]
\end{theorem}
\begin{proof}
Fix a point and write the map names for their evaluations.
Substitute the three exact formulas into the predictors.
Let \(E_v\) be the event that the two predicted mediator values
agree and the last prediction from this common value is correct
for the substituted target. This event depends only on the
three input evaluations. Its actual probability \(a_v\) has
mean at least \(a\) by the union bound.

Under the reference law of three independent uniform evaluations
make the invertible change to independent uniform coordinates
\[
       S=A+\beta(B+\alpha C),\qquad U_1=B+\alpha C,\qquad U_2=C .
\]
The two views are equivalent to \((S,U_1)\) and \((S,U_2)\).
The side information and the target after subtracting \(S-\beta B\)
are
\[
                   B=U_1-\alpha U_2,\qquad D_0=\Delta U_2 .
\]
Given \(S,B\), the variable \(U_2\) is uniform, so the conditional
guessing probability for \(D_0\) is \(1/d\) at every \(S\).
Lemma~\ref{multiview} bounds the reference mass of \(E_v\) by
\(\Psi_2(1/d)\). For \(d>1\), condition on \(S\) and apply
Lemma~\ref{twotrials} with \(X=U_1,Y=U_2,T=\alpha\) to obtain
the bound \(1/2\). Giving the decoder \(U_1\) as well determines
the first encoder value and leaves \(U_2\) uniform on a coset of
\(\ker\alpha\). This gives the other bound \(1/|\Delta(\ker\alpha)|\).

For subtraction take \(S=C+(\alpha-\beta)B,\ U_1=A+\beta B,\ U_2=B\).
The two views in reverse order are \((S,U_1)\) and \((S,U_2)\).
Now \(A=U_1-\beta U_2\) and \(T_\gamma-S-A=\Delta U_2\).
The same bounds apply with \(T=\beta\).

In either case the entropy deficit \(D_v\) of the three evaluations
from independent uniforms is at least \(\mathcal D(a_v\Vert b_*)\)
by projection to \(E_v\). Every ordered basis gives a bijection
from the triple of maps to its list of evaluation triples.
Subadditivity over the basis slots gives \(D\ge\sum_{j=1}^r D_{v_j}\).
The deficit is invariant under unit rescaling. A uniform basis has
uniform point marginals, so averaging and convexity prove
\eqref{eq:rankamp}.

To attain \(r\log 2\) take scalar binary maps, \(\alpha=\gamma=I\)
and \(\beta=0\). For independent uniform \(A,B\) set \(C=A+B\).
All input pairs are independent uniform, and \(D=r\log2\).
The readings are \(Y=A,\ W=A,\ Z=B\). Both views give the
mediator \(A\), and the last predictor returns \(B\).

To attain \((r/2)\log d\) take every module to be \(H^2\) for one nonzero
finite left module \(H\), and \(\alpha=I,\ \beta=0,\ \gamma=I\).
Condition independent uniform maps on the single map equality
\[
                         C_1=B_2+C_2+A_1 .
\]
For each fixed pair of maps the remaining map satisfies the
condition with probability \(|H|^{-r}\). Thus every pair remains
independent uniform and \(D=r\log|H|=(r/2)\log d\).
Here \(Y=B+C,\ W=A,\ Z=A+C\). The mediator \((A,C_1)\)
is read from \((A,Y)\) as \((A,Y_2+A_1)\) and directly from
\((W,C)\). The last predictor returns
\(A+(C_1,C_1-B_2-A_1)\).

Both examples transfer to subtraction. Rename the old inputs
\((A,B,C)\) as \((C',A',B')\) and take all three new operators
equal to \(I\). Now \(W_\beta=A'+B'\) and
\(T_\alpha=W_\beta+C'\), so the second view gives the old
first view \((C',A'+B')\). The first gives the old second
view \((C',B')\) in reverse order. Add \(A'\) to the old
decoded value \(C'+B'\) to obtain \(T_\gamma\).
\end{proof}

For nonsquare \(d\) we have \(\Psi_2(1/d)<d^{-1/2}\),
since the last nonzero entry in the proof of
Lemma~\ref{multiview} then lies strictly between zero and \(c\).
The translation bound improves this estimate at \(d=2,3\). When
\(\Delta(\ker\alpha)=\im\Delta\) in composition, or
\(\Delta(\ker\beta)=\im\Delta\) in subtraction, the bound at
zero error becomes \(D\ge r\log d\).

\begin{cor}\label{relationthreshold}
Suppose each shear is learned with mean local error at most
\(10^{-2}\) and identity coefficient on the added input.
Assume the joint training input has uniform evaluations at
distant pairs. At each point require the joint law of the two
input evaluations and the output evaluation to agree with its
training law. If \(\rho\le1/20\) and \(D\le0.39r\) in nats,
the tested relation holds exactly.
\end{cor}
\begin{proof}
The evaluation loss of a fixed rule depends only on the stated
point laws. At \(x=0.0034\) both budget functions are at least
\(3x-12x^2>10^{-2}\). Thus \eqref{evalopt} gives
\(u_i\le0.0134\), so \(a\ge0.9098\). Every nonzero defect gives
\[
  D/r\ge\mathcal D(0.9098\Vert 1/2)
    \ge\sum_{j=1}^9\frac{(0.8196)^{2j}}{2j(2j-1)}>0.39 .
\]
The series follows by integrating
\(\tfrac12\log((1+z)/(1-z))\) from \(0\) to \(0.8196\).
\end{proof}

\subsection{Precision at finite depth}
Let \(\mathcal O\) be a complete discrete valuation ring with
uniformizer \(\pi\) and finite residue field of size \(q\).
For a defect matrix between free modules over
\(\mathcal O/\pi^k\) let \(t_j\in[0,k]\) be its Smith exponents,
with \(t_j=k\) for zero factors. Then
\[
       \log d=\sum_j(k-t_j)\log q .
\]
For \(a>0\) the relation test controls the sum of the lengths
of all elementary divisors of the image. More precisely,
\eqref{eq:rankamp} gives
\[
  \sum_j(k-t_j)\le L,\qquad
  L=\left\lfloor\frac{2(D/r+H_{\rm bin}(a))}{a\log q}\right\rfloor .
\]
Indeed, for \(a>d^{-1/2}\) expand the binary divergence and
drop the nonnegative term \(-(1-a)\log(1-d^{-1/2})\).
For \(a\le d^{-1/2}\) use
\(H_{\rm bin}(a)\ge-a\log a\ge(a/2)\log d\).
In particular every entry of the defect is divisible by
\(\pi^{\max(0,k-L)}\), since each \(k-t_j\le L\) and this
divisibility is preserved by both changes of basis.

Consider a fixed finite or countable diagram with fixed finite
free ranks at its vertices. Suppose each specified composition
or subtraction relation is tested at all sufficiently large
depths, with \(a\) bounded below by a positive constant and
\(D=o(rk\log q)\) for that relation. The observation rank \(r\)
may vary. Then each relation is exact at every fixed lower depth
for all sufficiently large \(k\). Choose bases at the vertices
at each depth and lift all arrow matrices to \(\mathcal O\).
Compactness and diagonal extraction give a common convergent
subsequence. Its limit satisfies all the relations by continuity.
At any depth where the tests force equality, a list of distinct
endomorphisms containing zero and the identity and closed under
the tested subtraction and composition tables gives a unital
subring of the endomorphism ring.

\subsection{Integral lattices from paired observations}
To combine the primes, consider a pairing at each vertex and
measure it both on that vertex and across each arrow. We view
\(\mathbb Z\) diagonally in \(\widehat{\mathbb Z}\).

\begin{cor}\label{globaldiagram}
Let \(V_i,W_i\) be finite free \(\widehat{\mathbb Z}\)-modules
of equal rank \(n_i\) at each vertex. Let
\(b_i:V_i\times W_i\to\widehat{\mathbb Z}\) be bilinear and
nondegenerate over \(\mathbb Q_{p_i}\) for at least one prime
\(p_i\) per vertex. Let \(X_i,Y_i\) have laws on \(V_i,W_i\)
whose reductions span modulo every prime.
For every vertex and every \(\widehat{\mathbb Z}\)-linear
arrow \(f_e:V_i\to V_j\) in the diagram suppose that
independent draws in each test satisfy
\[
        b_i(X_i,Y_i)\in\mathbb Z\quad\text{a.s.},\qquad
        b_j(f_eX_i,Y_j)\in\mathbb Z\quad\text{a.s.}
\]
Then the laws are atomic. Their atom spans over \(\mathbb Z\)
are the unique full lattices carrying these laws and completing
to the given modules. The pairings and arrows descend integrally,
as do all verified relations, including differential and chain
homotopy identities.
\end{cor}
\begin{proof}
Work at one vertex. By Fubini choose \(n_i\) probes \(h_j\)
in \(W_i\) forming a basis modulo \(p_i\) such that
\(\Phi(x)=(b_i(x,h_j))_j\) takes almost every \(X_i\) into
\(\mathbb Z^{n_i}\). Choose \(n_i\) such inputs forming a basis
modulo \(p_i\). Their pairing matrix against the probes has
integer entries and determinant nonzero over \(\mathbb Q_{p_i}\).
That determinant is a nonzero integer, hence nonzero over every
\(\mathbb Q_p\). Factoring the matrix through \(\Phi\) shows
that \(\Phi\) is injective at every prime.

Thus \(L_i=\Phi^{-1}(\mathbb Z^{n_i})\) embeds into
\(\mathbb Z^{n_i}\) and contains the \(n_i\) independent inputs.
It is free of rank \(n_i\) and carries the law. An integral basis
reduces to a basis at every prime by the spanning hypothesis,
so completion identifies \(\widehat L_i\) with \(V_i\).
The law is supported on a countable set. Its positive-mass
atoms generate \(L_i\), since any proper subgroup would be
annihilated by a nonzero map \(L_i\to\F_p\) for some prime \(p\).
The same argument in any full lattice carrying the law with
the given completion proves uniqueness. Interchanging the
modules gives the opposite lattice \(M_i\).

Independence gives integral pairings on all pairs of atoms,
hence on \(L_i\times M_i\). The mixed test similarly gives
\(b_j(f_e L_i,M_j)\subseteq\mathbb Z\). At vertex \(j\) choose
the probes above among the atoms of \(Y_j\). The inverse-image
description of \(L_j\) now gives \(f_e L_i\subseteq L_j\).
Relations descend by injectivity into the completions. For
bounded complexes of these free lattices, reduction of the
actual differential matrices computes derived reduction.
\end{proof}

There is a finite-level form of the integrality test. For a
profinite scalar \(z\) let \(\ell_n(z)\) be the least absolute
value of an integer representing \(z\bmod n!\). Then \(\ell_n\)
is nondecreasing and
\[
       z\in\mathbb Z\quad\Longleftrightarrow\quad
                      \sup_n \ell_n(z)<\infty .
\]
Indeed the possible representatives in a fixed bounded interval
form nested finite sets. Thus a random profinite scalar is
integral almost surely exactly when the laws of \(\ell_n\) are
uniformly tight.

\begin{cor}[Integral diagrams from finite observations]\label{finitelevels}
Fix a finite or countable diagram of vertices, arrows and
composition or subtraction relations. At level \(n\) put two
free modules of fixed equal rank at each vertex over
\(\mathbb Z/n!\mathbb Z\), with a law on each module and a
bilinear pairing between them. Give each arrow a linear map
between the first modules at its endpoints. Assume the
following bounds.
\begin{enumerate}
\item At each fixed prime \(p\), test each relation on the
primary component of depth \(k=v_p(n!)\) for all sufficiently
large \(n\), with \(a\) bounded away from zero and
\(D=o(rk\log p)\).
\item For each vertex law and fixed \(p\), the mass outside
each hyperplane modulo \(p\) is bounded away from zero for all
sufficiently large \(n\). At each vertex the valuation of the
pairing determinant stays bounded at one fixed prime.
\item For each pairing at a vertex and across an arrow, the
least absolute representatives on independent draws form a
uniformly tight family as \(n\) varies.
\end{enumerate}
After choosing bases at each level there is a common subsequence
along which the matrices and laws converge at every fixed modulus.
The limiting diagram is the completion of an integral diagram
on the atom spans, with every specified relation exact.
\end{cor}
\begin{proof}
At each fixed factorial modulus the matrices range over finite
sets and the laws over compact probability simplices. Diagonal
extraction gives compatible limits. The primary precision estimate
makes each relation exact modulo every fixed prime power. The
hyperplane and determinant bounds pass to the limits.

Fix a pairing and \(\delta>0\). Choose \(K\) so its representative
exceeds \(K\) in absolute value with probability at most \(\delta\)
at every level. For \(n\ge m\), reduction from \(n!\) to \(m!\)
preserves this bound, since the least absolute value can only
decrease. Product laws converge modulo \(m!\), so for the limiting
pairing \(z\) we have \(\Pr\{\ell_m(z)>K\}\le\delta\) for every \(m\).
Monotone convergence and the integrality test give
\(z\in\mathbb Z\) almost surely. Corollary~\ref{globaldiagram}
now gives the integral diagram.
\end{proof}


\begin{thebibliography}{99}
\bibitem{AbbeSpirkl}
E. Abbe and S. Spirkl, Entropic matroids and their representation,
\emph{Entropy} \textbf{21} (2019), 948.
\bibitem{BCPLR}
M. Ben-Or, D. Coppersmith, M. Luby and R. Rubinfeld,
Non-Abelian homomorphism testing, and distributions close to their
self-convolutions, in \emph{Approximation, Randomization, and
Combinatorial Optimization}, LNCS 3122, Springer, 2004.
\bibitem{BLR}
M. Blum, M. Luby and R. Rubinfeld,
Self-testing/correcting with applications to numerical problems,
\emph{J. Comput. System Sci.} \textbf{47} (1993), 549--595.
\bibitem{GowersLong}
W. T. Gowers and J. Long, Partial associativity and rough
approximate groups, \emph{Geom. Funct. Anal.} \textbf{30}
(2020), 1583--1647.
\bibitem{HRY}
S. Huczynska, F. Rakhmonov and C. H. Yip, Majorization and
additive tuples in \(\mathbb Z_2^n\),
\href{https://arxiv.org/abs/2609.07855}{arXiv:2609.07855}, 2026.
\bibitem{KovacsNagy}
B. Kov\'acs and Z. L. Nagy, Avoiding intersections of given size
in finite affine spaces $\mathrm{AG}(n,2)$,
\href{https://arxiv.org/abs/2305.05632}{arXiv:2305.05632}, 2024.
\bibitem{MatusPartitions}
F. Mat\'u\v{s}, Matroid representations by partitions,
\emph{Discrete Math.} \textbf{203} (1999), 169--194.
\bibitem{WangZhao}
Y. Wang and X. Zhao, A Tur\'an number with no asymptotic leading
coefficient, \href{https://hexagonmath.org/pdf/2612.00389v1}{Hexagon 2612.00389v1}, 2026.
\bibitem{Yashfe}
G. Yashfe, On the recognition problem for limits of entropy functions,
\href{https://arxiv.org/abs/2509.06302}{arXiv:2509.06302}, 2025.
\end{thebibliography}
\end{document}